\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\colorlet{copper}{orange!75!black}
\colorlet{inkmuted}{black!55}
\tikzset{spiralline/.style={inkmuted,line width=0.25pt},
         sq/.style={copper,line width=1pt},
         sqdot/.style={copper}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cA}{\mathcal A}
\newcommand{\eps}{\varepsilon}

\title[Inscribed rectangles: quadratic variation and distorted spirals]{Inscribed rectangles at the quadratic variation threshold and on distorted spirals}
\author{Vamshi Jandhyala}
\address{London, United Kingdom}
\email{vamshi.jandhyala@gmail.com}

\date{Version 3, 16 December 2026}
\begin{document}

\begin{abstract}
Does every Jordan curve contain a rectangle of each prescribed shape?
Asano and Ike proved this for Liouville regular curves. We prove Liouville
regularity for Jordan curves of finite $2$-variation, more generally for curves
on which the areas of the convex hulls of disjoint subarcs have bounded sums.
A bound $Cd^\alpha$ on the smaller arc diameter between endpoints at distance
$d$ also suffices when $\alpha>1/3$, and the threshold is sharp. We give an
example outside the earlier sufficient criteria even after bi-Lipschitz
changes of coordinates.

For spirals $r(t)e^{2\pi it}$ with continuous nonincreasing radius tending to
zero and no exponential upper bound, every tail contains every rectangle
type. Earlier research notes give squares under the stronger condition
$\int r^2=\infty$. Our conclusion survives arbitrary bi-Lipschitz distortion
under a scaling hypothesis on $r$ or when $r(t+1)/r(t)\to1$.
For distortions differentiable at the centre, the absence of an exponential
upper bound suffices even with abrupt drops in radius. When the derivative
has unequal singular values, we need only a sequence of arbitrarily late two-turn intervals
with relative radial loss tending to zero. We give an explicit perturbation
bound for the corresponding ellipse. Finally, an arc crossing each small
circle about a point once, with a power bound on subarc diameters in terms
of endpoint distance, contains every rectangle type in every tail unless
it is Liouville regular, even when the winding repeatedly reverses. The earlier notes give squares
on smooth loops of this kind with bounded reversals.
\end{abstract}

\maketitle

\section{The question and the results}

Draw a closed curve that does not cross itself. Can you always find four points on it that are the corners of a square? Toeplitz asked this in 1911~\cite{Toeplitz}, and it is still open. The rectangular version asks more: for every angle $\theta\in(0,\pi)$, are there four points on the curve forming a rectangle whose diagonals meet at angle $\theta$? We call such a rectangle a \emph{$\theta$-rectangle}; $\theta=\pi/2$ gives squares. Some rectangle always exists (Vaughan, see~\cite{Meyerson}), and Greene and Lobb proved that every Jordan curve inscribes rectangles of a set of shapes of positive measure~\cite{GLmeasure}. For each prescribed shape the answer is known only for restricted classes: smooth curves~\cite{GL}, curves made of two graphs with Lipschitz constant~$1$~\cite{GLgraphs}, and, through a criterion of Asano and Ike~\cite{AI1}, every \emph{Liouville regular} Jordan curve (Definition~\ref{def:LR}). That class contains the rectifiable and the locally monotone curves~\cite{AI1}, the curves of finite $p$-variation for $p<2$ (Li and Pan~\cite{LP}), and the boundaries of Hölder domains, in particular all quasicircles~\cite{AI2}. Matschke's survey~\cite{Matschke} describes the older history.

Figure~\ref{fig:intro} shows a curve outside all of these classes, with a square on it. Take the spiral $(1+t)^{-1/2}e^{2\pi it}$ for $t\ge 2$, measured in turns, and move every point $p$ to $p+v|p|$ with $v=(0.4,0)$. This map is a bi-Lipschitz homeomorphism of the plane; it sends each circle about the origin to a circle of the same radius whose centre has moved along $v$. The distorted spiral is not rectifiable, its distance from its limit point rises and falls on every turn, and it is not Liouville regular (Proposition~\ref{prop:scope} below). Yet a square sits on it, with its four corners on four different turns. Its corners are at distances $0.2314$, $0.2453$, $0.1369$ and $0.1102$ from the limit point, far from equal. But the squared distances of opposite corners have equal sums, $0.2314^2+0.1369^2\approx0.2453^2+0.1102^2\approx0.0723$, and that turns out to be the whole point.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.62]
\input{figs/fig1-spiral0.tex}
\fill[black] (0,0) circle (1.4pt);
\node[below] at (0,-4.4) {\small (a) the spiral};
\end{tikzpicture}\hspace{1.2em}
\begin{tikzpicture}[scale=0.62]
\input{figs/fig1-spiral.tex}
\draw[sq] (0.9243,-1.0363) -- (1.4414,0.2970) -- (0.1081,0.8141) -- (-0.4090,-0.5192) -- cycle;
\fill[sqdot] (0.9243,-1.0363) circle (1.6pt);
\fill[sqdot] (1.4414,0.2970) circle (1.6pt);
\fill[sqdot] (0.1081,0.8141) circle (1.6pt);
\fill[sqdot] (-0.4090,-0.5192) circle (1.6pt);
\fill[black] (0,0) circle (1.4pt);
\node[below] at (0.8,-4.4) {\small (b) its image under $p\mapsto p+v|p|$};
\end{tikzpicture}
\caption{(a) The spiral $(1+t)^{-1/2}e^{2\pi it}$, $2\le t\le 56$; the dot is its limit point. (b) Its image under $p\mapsto p+v|p|$, $v=(0.4,0)$, with an inscribed square (copper) whose corners lie on four different turns, at $t=26.82$, $31.05$, $49.29$ and $39.59$. Distance from the limit point is not monotone along this spiral. Theorem~\ref{thm:A} shows that every tail of it contains every rectangle shape. The square was found with a quasi-Newton solver (MINPACK's hybrid method), continued from the undistorted spiral (\texttt{verify/figs.py}).}
\label{fig:intro}
\end{figure}

Throughout, $e(t)=e^{2\pi it}$, and a \emph{tail} of a path $Z:[t_*,\infty)\to\R^2$ is its restriction to $[t_0,\infty)$ for some $t_0$. A set \emph{contains every rectangle type} if for every $\theta\in(0,\pi)$ it contains the four vertices of a $\theta$-rectangle.

\subsection{Curves with small area}
The criterion of Asano and Ike asks for control of the integrals $\int y\,dx$ along approximations of the curve, and on a closed polygon such an integral is a signed area. So we measure a curve by how much area its disjoint pieces can span. Let $\gamma:[0,1]\to\R^2$ be a Jordan curve, $\gamma(0)=\gamma(1)$ and $\gamma$ injective on $[0,1)$. For a closed interval $J\subseteq[0,1]$ put
\[
\diam J=\diam\gamma(J),\qquad h(J)=\area\conv\gamma(J),\qquad \cA(\gamma)=\sup\sum_j h(J_j),
\]
the supremum over finite families of closed intervals with pairwise disjoint interiors. So $\cA(\gamma)$ is the largest total area that the convex hulls of disjoint pieces of the curve can have.

\begin{theorem}\label{thm:area}
A Jordan curve with $\cA(\gamma)<\infty$ is Liouville regular, and so it inscribes a $\theta$-rectangle for every $\theta\in(0,\pi)$. This holds in particular if $\gamma$ has finite $2$-variation, or if in some orthonormal frame the coordinates have finite $p$-variation and finite $q$-variation with $1/p+1/q=1$, or if the curve is a finite cyclic concatenation of arcs each of these kinds, in possibly different frames.
\end{theorem}

Li and Pan~\cite{LP} proved Liouville regularity for finite $p$-variation with $p<2$ and remark that strictness is essential to their method, which uses Young integration; Asano and Ike~\cite{AI2} need $1/p+1/q>1$ for the two coordinates. Theorem~\ref{thm:area} is the endpoint $p=2$, and more generally the conjugate case $1/p+1/q=1$. Asano and Ike also remark that a Jordan arc admitting a geometric $2$-rough-path enhancement is Liouville regular~\cite[Rem.~3.6]{AI2}. The first level of such a path has vanishing $2$-variation~\cite[Rem.~7.1]{AI2}, and finite $2$-variation does not give that: the graph of the Takagi--Landsberg function with Hurst parameter $1/2$, closed by a polygon below it, is a Jordan curve of finite $2$-variation whose quadratic variation along dyadic partitions is positive~\cite[Thm~2.1, Rem.~2.9]{MS}. (That curve is Liouville regular for another reason: one coordinate has bounded variation~\cite[Prop.~3.7]{AI2}.) Theorem~\ref{thm:area} needs no enhancement, and its main hypothesis, $\cA(\gamma)<\infty$, bounds areas of convex hulls rather than a variation.

The second criterion needs only a bound on how far a short arc can wander. For points $u,v$ on a Jordan curve, write $\delta(u,v)$ for the smaller of the diameters of the two arcs between them. Curves with $\delta(u,v)\le C|u-v|$ are the quasicircles. For Jordan domains, a bound $\delta(u,v)\le\psi(C|u-v|)$ is the three point property with control function $\psi$, studied by Guo~\cite{Guo}.

\begin{theorem}\label{thm:alpha}
If a Jordan curve satisfies $\delta(u,v)\le C|u-v|^{\alpha}$ for all $u,v$ with some $C$ and some $\alpha>1/3$, then it is Liouville regular and inscribes every rectangle type.
\end{theorem}

\begin{theorem}\label{thm:sep}
There is a Jordan curve $\Gamma$ satisfying the hypothesis of Theorem~\ref{thm:alpha} with $\alpha=2/5$ such that: for every bi-Lipschitz homeomorphism $U$ of the plane, both coordinates of $U\circ\Gamma$ have infinite $2$-variation on every arc of $\Gamma$ that ends at a certain point $0$ from one side; $\cA(\Gamma)=\infty$; $\Gamma$ is neither rectifiable nor locally monotone; and its inner domain contains points at arbitrarily large inner distance from any fixed interior point. Consequently $\Gamma$ is not covered by Theorem~\ref{thm:area}, by Li and Pan~\cite{LP}, by the rectifiable or locally monotone cases of~\cite{AI1}, or by either of the sufficient conditions of Asano and Ike~\cite[Thms~1.6, 1.7]{AI2}, even with area preservation dropped from their type~(iii).
\end{theorem}

The exponent $1/3$ in Theorem~\ref{thm:alpha} is exact. For a general modulus the threshold is an integral test.

\begin{theorem}\label{thm:sharp}
Let $\omega$ be continuous and strictly increasing on $[0,d_0]$, with $\omega(0)=0$ and $\omega(d)\ge d$. Every Jordan curve with $\delta(u,v)\le C\omega(|u-v|)$ for $|u-v|\le d_0$ and some $C$ is Liouville regular if and only if
\[
\int_0^{d_0}\frac{\omega(d)^3}{d^2}\,dd<\infty .
\]
When the integral diverges, a curve made of two spiral arms and a semicircle satisfies the bound and is not Liouville regular. For $\omega(d)=d^{1/3}$ that curve can be chosen with finite $p$-variation for every $p>2$.
\end{theorem}

For $\omega(d)=d^\alpha$ the test reads $\alpha>1/3$, and for $\omega(d)=d^{1/3}(\log(1/d))^{-\kappa}$ it reads $\kappa>1/3$. The theorem concerns Liouville regularity only. When $\omega(d)\le Cd^\beta$ for some $\beta>0$, as in both examples, the curves it constructs have a power turning bound and still inscribe every rectangle type, by Theorem~\ref{thm:radial} below.

\subsection{Spirals}
The second group of results constructs rectangles directly, without Liouville regularity. The simplest case needs only monotonicity.

\begin{theorem}\label{thm:mono}
Let $f$ be positive, continuous and nonincreasing on $[t_*,\infty)$, with $f\to0$ and no bound $f(t)\le Ce^{-ct}$ with $C,c>0$. Then every tail of $\sqrt{f(t)}\,e(t)$ contains every rectangle type.
\end{theorem}

Asano and Ike showed that the spiral with radius $\vartheta^{-a}(\log\vartheta)^{-b}$ at angle $\vartheta$ is Liouville regular exactly when $2a>1$, or $2a=1$ and $2b>1$~\cite[Thm~6.3]{AI2}. Theorem~\ref{thm:mono} covers all of these spirals, on both sides of that threshold. The next two theorems allow an arbitrary bi-Lipschitz distortion, which destroys monotonicity of the radius about any centre (Figure~\ref{fig:intro}).

\begin{theorem}\label{thm:A}
Let $\Phi$ be a bi-Lipschitz homeomorphism of $\R^2$ and $r$ positive and continuous on $[t_*,\infty)$. Suppose there are $T_n\to\infty$, $c_n>0$ and a decreasing homeomorphism $g$ of $(0,\infty)$ onto itself with
\begin{equation}\label{eq:scaling}
r(T_ns)/c_n\to g(s)\qquad\text{locally uniformly for }0<s<\infty.
\end{equation}
Then every tail of $\Phi(r(t)e(t))$ contains every rectangle type. This applies to $r(t)=t^{-a}(\log t)^{-b}$ for every $a>0$ and $b\in\R$.
\end{theorem}

\begin{theorem}\label{thm:A2}
Let $\Phi$ be a bi-Lipschitz homeomorphism of $\R^2$, and let $r$ be continuous and strictly decreasing to $0$ with $r(t+1)/r(t)\to1$. Let $Z(t)=\Phi(r(t)e(t))+o(r(t))$ be any continuous path. If some tail of $Z$ misses a $\theta$-rectangle for some $\theta$, then $\sum_j r(j)^p<\infty$ for every $p>0$.
\end{theorem}

\begin{corollary}\label{cor:nonrect}
Under the hypotheses on $\Phi$ and $r$ in Theorem~\ref{thm:A2}, if $\sum_jr(j)=\infty$, in particular if the path $\Phi(r(t)e(t))$ is not rectifiable, then every tail of it contains every rectangle type. This includes $r(t)=1/\log t$.
\end{corollary}

Corollary~\ref{cor:nonrect} follows from Theorem~\ref{thm:A2} with $p=1$; the second clause holds because each turn of the path has length at most $\Lambda(1+2\pi)r(j)$, where $\Lambda$ is the bi-Lipschitz constant (split each increment into its radial and angular parts). The next proposition shows that these spirals usually lie outside the Liouville regular class, so that Theorems~\ref{thm:mono} to~\ref{thm:A2} reach curves that the Asano and Ike criterion does not.

\begin{proposition}\label{prop:scope}
Let $\Phi$ and $r$ be as in Theorem~\ref{thm:A2} and let $\gamma$ be the arc $\Phi(r(t)e(t))$, $t\ge t_*$, completed by its limit point $\Phi(0)$. If $\sum_j r(j)^2=\infty$, then $\gamma$ is not Liouville regular, and neither is any Jordan curve containing it.
\end{proposition}

For example, two arms $\pm t^{-1/2}e(t)$, $t\ge1$, joined at the origin and closed by a unit semicircle form a Jordan curve (Li and Pan use the same construction with exponents above $1/2$~\cite[Example~5.1]{LP}); its image under any bi-Lipschitz homeomorphism is not Liouville regular by Proposition~\ref{prop:scope}, and by Theorem~\ref{thm:A} it inscribes every rectangle type on one arm alone.

\subsection{Slow turns and reversing windings}
The summability conclusion of Theorem~\ref{thm:A2} is not needed. Write
\[
D(s)=\frac{\max_{|p|=s}|\Phi(p)-\Phi(0)|}{\min_{|p|=s}|\Phi(p)-\Phi(0)|}
\]
for the eccentricity of the image of the circle of radius $s$.

\begin{theorem}\label{thm:ratio}
Let $\Phi$ be a bi-Lipschitz homeomorphism of $\R^2$ with constant $\Lambda$, and fix $\theta\in(0,\pi)$. There is $\eps=\eps(\Lambda,\theta)>0$ with the following property. Let $r$ be positive, continuous and nonincreasing on $[t_*,\infty)$, with $r\to0$ and no bound $r(t)\le Ce^{-ct}$ with $C,c>0$, and let $Z(t)=\Phi(r(t)e(t))+o(r(t))$ be a continuous path. If
\[
\text{(i)}\ \limsup_{t\to\infty}\Big(1-\frac{r(t+1)}{r(t)}\Big)<\eps\qquad\text{or}\qquad\text{(ii)}\ \limsup_{s\to0}D(s)<1+\eps,
\]
then every tail of $Z$ contains a $\theta$-rectangle.
\end{theorem}

\begin{corollary}\label{cor:ratio}
If $\Phi$ is a bi-Lipschitz homeomorphism of $\R^2$ and $r$ is positive, continuous and nonincreasing with $r\to0$ and $r(t+1)/r(t)\to1$, then every tail of $\Phi(r(t)e(t))+o(r(t))$ contains every rectangle type. This includes $r(t)=e^{-\sqrt t}$, which has no scaling limit as in Theorem~\ref{thm:A} and about which Theorem~\ref{thm:A2} says nothing.
\end{corollary}

Corollary~\ref{cor:ratio} contains Corollary~\ref{cor:nonrect}. If $\Phi$ is differentiable at $0$ and its derivative is a similarity,
then $D(s)\to1$ and condition~(ii) allows sudden drops in the radius.
In fact \emph{any} invertible derivative suffices under the same hypothesis
of no exponential upper bound. When the derivative has unequal singular
values, rescaling two nearly constant turns gives an ellipse on which we
can locate each prescribed rectangle stably. In this case even
$\limsup_{t\to\infty} r(t+2)/r(t)=1$ suffices
(Theorem~\ref{thm:derivative}).

All the spirals so far turn the same way forever. The last result lets the winding change direction as often as it likes. Fix a point $p$ and a continuous real function $\varphi$ on $(0,R]$, and consider the arc
\begin{equation}\label{eq:radial}
z(r)=p+r\,e(\varphi(r)),\quad 0<r\le R,\qquad z(0)=p,
\end{equation}
which crosses each circle about $p$ of radius at most $R$ exactly once. Its tails are the subarcs $z([0,\rho])$, $\rho>0$. It has a \emph{power turning bound} if for some $C$ and $\alpha\in(0,1]$, $\diam z([r_1,r_2])\le C|z(r_1)-z(r_2)|^\alpha$ for $0<r_1<r_2\le R$. Put
\[
G(r)=r^2\varphi(r)-R^2\varphi(R)-\int_R^r2s\varphi(s)\,ds,
\]
which is $\int_R^rs^2\,d\varphi(s)$ when $\varphi$ is smooth.

\begin{proposition}\label{prop:signed}
The arc~\eqref{eq:radial} is Liouville regular if and only if $G(r)$ has a finite limit as $r\to0$.
\end{proposition}

The integral is signed, so windings of opposite sense cancel. Remark~\ref{rem:alternating} gives a curve that is Liouville regular only because of this cancellation.

\begin{theorem}\label{thm:radial}
If the arc~\eqref{eq:radial} has a power turning bound and is not Liouville regular, then every tail of it contains every rectangle type. Consequently every Jordan curve that is a finite cyclic concatenation of Liouville regular arcs and arcs of the form~\eqref{eq:radial} with power turning bounds contains every rectangle type.
\end{theorem}

No monotonicity of $\varphi$ is assumed. Theorem~\ref{thm:mono} is the case of monotone $\varphi$, without the turning bound but also without reversals. The curves of Theorem~\ref{thm:sharp} with $\omega(d)\le Cd^\beta$, $\beta>0$, have radial arms satisfying the power turning hypothesis of Theorem~\ref{thm:radial}, so they inscribe every rectangle type even when the windings alternate in direction from one scale to the next.

\subsection{Earlier work on spirals}\label{sec:earlier}
Parts of the spiral results have precedents, which we learned of after the work on them was done; the notes below were cited in the first version, but the overlap of their Lemma~6, Theorem~10 and Corollaries~11 and~12 with the second version's results was found only afterwards. Identity~\eqref{eq:alt} below is the British flag theorem, and Fabian used it, in the form of a sum of squared radii, to study squares on the Archimedean spiral~\cite{Fabian}. Public research notes posted in October 2026~\cite{ZZsq,ZZphase,ZZfield}, written by AI systems and marked by their author as not yet read by a human mathematician, contain several of our ingredients in the case of squares. They prove the square case of Theorem~\ref{thm:mono} under the stronger hypothesis $\int f=\infty$~\cite[Thm~5]{ZZsq}, which excludes spirals such as $f(t)=e^{-2\sqrt t}$. For squares on undistorted spirals they give the alternating-sum criterion of Lemma~\ref{lem:nosign}, the reduction to affine or exponential profiles of Lemma~\ref{lem:affexp}, and its consequence for scaling profiles~\cite{ZZphase}. They also observe that a nondegenerate square on a limit of rescaled copies of a curve lifts to the curve itself, the idea behind Lemma~\ref{lem:singular}~\cite{ZZphase}. And they classify, with a computer-assisted proof, the continuous line fields on which every small square is degenerate, an analogue of Section~\ref{sec:rigid} for squares~\cite{ZZfield}. The functional equation in Lemma~\ref{lem:affexp} is classical: it is Nagumo's characterisation of the translation-equivariant quasi-arithmetic means~\cite[Thm~1.131]{Gag}. What is new here is every rectangle shape in place of the square, the weaker hypothesis of Theorem~\ref{thm:mono}, the regularisation of a measurable line field in Section~\ref{sec:rigid}, which is what allows an arbitrary bi-Lipschitz distortion (the notes allow the squared radius to stray by $1\%$ from a monotone spiral whose squared radius $\phi$ has $\int\phi=\infty$, and the angle by any bounded amount~\cite[Thms~8, 10]{ZZsq}), and with it Theorems~\ref{thm:A} and~\ref{thm:A2}. Also new is Proposition~\ref{prop:scope} for distorted spirals, which Section~\ref{sec:scope} proves directly from Liouville primitives and area. For curves that are regular $C^1$ embeddings away from the centre, the conclusion of Proposition~\ref{prop:scope} follows from a lemma of Asano and Ike~\cite[Lemma~6.2]{AI2}, as the notes observe~\cite[Lemma~6]{ZZsq}. The results added in the second version also have precedents in the notes. The same lemma of the notes proves the criterion of Proposition~\ref{prop:signed} for such curves, and Proposition~\ref{prop:signed} extends it to a merely continuous angle. Lemma~\ref{lem:polar}, which gives condition~(ii) of Theorem~\ref{thm:ratio}, is a result of the same kind as the notes' Theorem~10~\cite{ZZsq}, for every rectangle type and with no exponential upper bound in place of $\int\phi=\infty$, but with a tolerance that depends on the bound for the angle. For a single continuous arm into the centre whose angle never unwinds by more than a bounded number of turns, and along which a swept-area integral diverges, the notes give squares in every tail~\cite[Cor.~11]{ZZsq}; and for Jordan loops that are $C^1$ away from the centre and, along each of the two arcs into it, have nonincreasing distance from it and unwind by at most a bounded number of turns, they give a square~\cite[Cor.~12]{ZZsq}. Theorem~\ref{thm:radial} overlaps this: it asks for a power turning bound and a single crossing of each small circle, and in return allows reversals of any size, needs no smoothness, and gives every rectangle type. The construction behind the last sentence of Theorem~\ref{thm:sharp} adapts Li and Pan's Example~5.1~\cite{LP}, two spiral arms closed by a circular arc with $p$-variation estimated turn by turn; their arms have power-law radii, while ours wind in bands at a piecewise linear rate and may reverse. We know of no precedent for Theorems~\ref{thm:area} to~\ref{thm:sep}, or for condition~(i) of Theorem~\ref{thm:ratio}, which allows an arbitrary bi-Lipschitz distortion with no control at the centre. That the exponent $1/3$ cannot be lowered in Theorem~\ref{thm:alpha} can also be read off from~\cite[Thm~6.3]{AI2}: the spiral $t^{-1/2}e(t)$ satisfies $\delta\le Cd^{1/3}$ and is not Liouville regular. The integral test of Theorem~\ref{thm:sharp} is, as far as we know, new. Our search for earlier work was not exhaustive.

\subsection{How the proofs go}
Theorems~\ref{thm:area} and~\ref{thm:alpha} verify the Asano and Ike criterion. It asks for smooth approximations of the curve whose running integrals $\int y\,dx$ converge. On a simple polygon these integrals over short pieces are signed areas of the pieces closed by their chords; a simple polygonal arc splits into excursions away from its chord, and each excursion's area is at most the area of the convex hull of a piece of the original curve (Figure~\ref{fig:excursion}). That gives Theorem~\ref{thm:area}. For Theorem~\ref{thm:alpha} the same integral is cut by dyadic annuli around the two ends of the arc, and the Hölder-type bound limits how often the curve can come back.

Theorems~\ref{thm:mono} to~\ref{thm:A2} use one identity. If $w_1,w_2,w_3,w_4$ are the corners of a rectangle in order, then
\begin{equation}\label{eq:alt}
|w_1|^2-|w_2|^2+|w_3|^2-|w_4|^2=0,
\end{equation}
whatever the centre of the rectangle. In words: the squared distances from any point to opposite corners have equal sums. On a spiral whose squared radius is $f(t)$, four points on four turns at nearly the same distance form a rectangle once their angles are right, and their angles can be adjusted by fractions of a turn; what remains is the single equation $f(t_1)-f(t_2)=f(t_4)-f(t_3)$, comparing the drops of $f$ across two pairs of turns (Figure~\ref{fig:drops}). If one choice of turns makes the left drop larger and a shifted choice makes it smaller, a continuity argument in four variables produces the rectangle. For monotone $f$ this sign change comes from the lack of an exponential bound. For a distorted spiral we first blow up: if a rectangle type were missing, every limit of rescaled pieces of the curve would be a family of nested loops on which a certain $4\times4$ determinant is singular almost everywhere, and a rigidity argument (Section~\ref{sec:rigid}) shows that the loops must be concentric circles. On concentric circles the drop comparison forces $f$ to be affine or exponential, which is impossible for a scaling limit that tends to infinity at $0$.

Theorem~\ref{thm:ratio} replaces the blow-up at every scale by a comparison inside windows of a few turns, where the radius is known up to a small relative error and the angle up to a bounded error; when the loss per turn tends to $0$, the radius between two well-chosen times is forced to decay exactly exponentially, and two such stretches at different rates give the sign change. Theorem~\ref{thm:radial} works with the angle as a function of the logarithm of the radius. If a rectangle type is missing and, for some $a>0$, the angle is not $O(r^{-a})$, a rescaled piece of the angle converges to a continuous profile $F$, and the missing rectangle forces the identity $F(2b-d)-F(2a-c)=F(b)-F(a)$ for any two equal-height passages $(a,b)$ and $(c,d)$ of $F$. Only constant, affine and logarithmic profiles satisfy it, and the rescaling excludes each of them. So the angle is $O(r^{-a})$ for every $a>0$, and Proposition~\ref{prop:signed} then gives Liouville regularity.

Section~\ref{sec:prelim} collects the tools. Theorems~\ref{thm:area}, \ref{thm:alpha} and~\ref{thm:sep} are proved in Sections~\ref{sec:area}, \ref{sec:local} and~\ref{sec:twisted}, Theorem~\ref{thm:mono} in Section~\ref{sec:mono}, and Theorems~\ref{thm:A}, \ref{thm:A2} and Proposition~\ref{prop:scope} in Sections~\ref{sec:blowup} to~\ref{sec:scope}. Proposition~\ref{prop:signed}, Theorem~\ref{thm:sharp}, Theorem~\ref{thm:radial} and Theorem~\ref{thm:ratio} are proved in Sections~\ref{sec:signed} to~\ref{sec:ratio}. Section~\ref{sec:abrupt} treats distortions differentiable at the centre
by a four-variable perturbation argument. Section~\ref{sec:open} lists what is left.

\section{Tools}\label{sec:prelim}

\subsection{Rectangles}
Identify $\R^2$ with $\C$ and write $J$ for multiplication by $i$. Fix $\theta\in(0,\pi)$ and put
\[
k=\tan(\theta/2),\qquad A=\frac1{1+ik},\qquad B=\frac{ik}{1+ik}.
\]

\begin{lemma}\label{lem:vertices}
For distinct $x,y\in\C$ the points $x$, $z=Ay+Bx$, $y$, $w=By+Ax$ are the corners, in order, of a $\theta$-rectangle with diagonals $xy$ and $zw$.
\end{lemma}

\begin{proof}
$A+B=1$ and $A-B=(1-ik)/(1+ik)=e^{-i\theta}$. So $z+w=x+y$ and $z-w=e^{-i\theta}(y-x)$: the diagonals share a midpoint, have equal positive length and meet at angle $\theta$.
\end{proof}

\begin{lemma}[the British flag theorem]\label{lem:alt}
If $w_1+w_3=w_2+w_4$ and $|w_1-w_3|=|w_2-w_4|$ then \eqref{eq:alt} holds.
\end{lemma}

\begin{proof}
$|a|^2+|b|^2=\tfrac12(|a+b|^2+|a-b|^2)$ for any $a,b$; apply it to $(w_1,w_3)$ and to $(w_2,w_4)$.
\end{proof}

The next lemma says that four points at nearly equal distances from the origin can be arranged into a $\theta$-rectangle by choosing their angles, provided \eqref{eq:alt} holds. Angles are measured in turns.

\begin{lemma}\label{lem:local}
There are an open neighbourhood $N$ of $(1,1)$ in $\R^2$ and continuous functions $p_2,p_3,p_4:N\to(0,1)$ such that for $(s_2,s_3)\in N$ the points
\[
w_1=1,\quad w_j=\sqrt{s_j}\,e(p_j(s_2,s_3))\ (j=2,3,4),\qquad s_4=1+s_3-s_2,
\]
are, in this order, the corners of a $\theta$-rectangle. At $(1,1)$ the values are $p_2=\theta/2\pi$, $p_3=1/2$, $p_4=1/2+\theta/2\pi$.
\end{lemma}

\begin{proof}
Write a $\theta$-rectangle as $w_1=m+h$, $w_2=m+he^{i\theta}$, $w_3=m-h$, $w_4=m-he^{i\theta}$ with $m\in\C$ and $h>0$. The map $(\Re m,\Im m,h)\mapsto(|w_1|^2,|w_2|^2,|w_3|^2)$ has, at $(0,0,1)$, the derivative with rows $2(1,0,1)$, $2(\cos\theta,\sin\theta,1)$ and $2(-1,0,1)$, whose determinant is $16\sin\theta\ne0$. By the inverse function theorem the first three squared radii near $(1,1,1)$ determine $(m,h)$ continuously; fix the first at $1$. By Lemma~\ref{lem:alt} the fourth is $1+s_3-s_2$. Rotating so that $w_1=1$, the angles of $w_2,w_3,w_4$ are continuous and take the stated values at the base point, which lie in $(0,1)$; shrink $N$ so that they stay there.
\end{proof}

We use the lemma in the reverse direction: if four points have squared distances $\rho, \rho s_2,\rho s_3,\rho s_4$ from the origin with $s_4=1+s_3-s_2$ and $(s_2,s_3)\in N$, and their angles exceed the first by $p_2,p_3,p_4$ modulo $1$, then they are a rotated and scaled copy of the rectangle of Lemma~\ref{lem:local}, hence a $\theta$-rectangle.

\subsection{Cited results}
We use the following theorems from the literature.

\begin{definition}[Asano and Ike~{\cite[Def.~1.2]{AI2}}]\label{def:LR}
A Jordan curve $c$, viewed as a $1$-periodic map $\R\to\R^2$, is \emph{Liouville regular} if there are $C^1$ embeddings $c_n$ of the circle with $c_n\to c$ uniformly, such that the functions $f_n(t)=\int_0^t y_n\,dx_n$ along $c_n=(x_n,y_n)$ converge uniformly on compact subsets of $\R$ to a continuous function, its \emph{Liouville primitive}. Jordan arcs are defined in the same way on a compact interval~\cite[Def.~1.5]{AI2}.
\end{definition}

Asano and Ike first asked for smooth approximants~\cite[Def.~1.1]{AI1}; $C^1$ approximants give the same class~\cite[Rem.~1.3]{AI2}.

\begin{theorem}[Asano and Ike~{\cite[Thm~1.3]{AI1}}]\label{thm:AI}
A Liouville regular Jordan curve inscribes a $\theta$-rectangle for every $\theta\in(0,\pi)$.
\end{theorem}

Guillermou obtained this theorem independently~\cite[\S1]{AI2}.

\begin{theorem}[Boedihardjo and Geng~{\cite[Thm~2.2]{BG}}]\label{thm:BG}
Let $\gamma:[0,1]\to\R^2$ be a Jordan curve and $0<\tau_1<\dots<\tau_k<1$. For every $\eps>0$ there is a partition of $[0,1]$ containing every $\tau_i$, with mesh less than $\eps$, whose piecewise linear interpolation of $\gamma$ is a Jordan curve.
\end{theorem}

\begin{theorem}[Poincaré and Miranda, see~\cite{Kulpa}]\label{thm:PM}
Let $Q=\prod_{i=1}^n[a_i,b_i]$ and $F:Q\to\R^n$ continuous with $F_i<0$ on the face $\{x_i=a_i\}$ and $F_i>0$ on $\{x_i=b_i\}$ for each $i$. Then $F$ has a zero in the interior of $Q$.
\end{theorem}

We also use Rademacher's theorem (a Lipschitz map between Euclidean spaces is differentiable almost everywhere~\cite[Thm~3.2]{EG}), Brouwer's fixed point theorem, and the Arzelà-Ascoli theorem.

\section{Small area implies Liouville regularity}\label{sec:area}

\subsection{Local smallness}
Write $\cA(I)$ for the supremum in the definition of $\cA$ restricted to subintervals of $I$.

\begin{lemma}\label{lem:localsmall}
If $\cA(\gamma)<\infty$ then $\cA(I)\to0$ as $|I|\to0$, uniformly in the position of $I$.
\end{lemma}

\begin{proof}
If not, there are $\eps>0$ and intervals of length tending to $0$, each with $\cA(I)>\eps$, accumulating at a point $t$. Near $t$ every small interval $J$ has $h(J)\le(\diam J)^2<\eps/8$, by continuity and the bounding-box estimate. Take a family with sum greater than $3\eps/4$ inside one of these intervals and discard the at most two of its members whose closures contain $t$: the rest has sum greater than $\eps/2$ and lies at positive distance from $t$. Repeat in a smaller neighbourhood of $t$ disjoint from what has been kept. Joining the families gives finite families with arbitrarily large sums, so $\cA(\gamma)=\infty$.
\end{proof}

\subsection{The polygon estimate}
Let $P$ be a Jordan polygon interpolating $\gamma$ over a partition of $[0,1]$, as in Theorem~\ref{thm:BG}, parametrised so that $P(t_i)=\gamma(t_i)$ at the partition points. For an interval $I=[s,t]$ of length less than $1$ put
\[
E_P(I)=\int_{P|_I}y\,dx-\tfrac12\big(y_P(s)+y_P(t)\big)\big(x_P(t)-x_P(s)\big),
\]
the integral of $y\,dx$ around the arc $P|_I$ closed by its chord. Write $I^+$ for the smallest interval with partition points as ends that contains $I$.

\begin{lemma}\label{lem:excursion}
$|E_P(I)|\le 2\,\cA(I^+)$.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1]
\draw[inkmuted,dashed] (-0.3,0)--(8.3,0);
\fill[copper!12] (0.6,0)--(1.0,1.3)--(1.9,1.5)--(2.4,0.4)--(2.6,0)--cycle;
\fill[copper!12] (2.6,0)--(3.2,-1.0)--(4.1,-0.8)--(4.6,0)--cycle;
\fill[copper!12] (4.6,0)--(5.2,0.9)--(6.0,1.2)--(6.6,0.5)--(7.0,0)--cycle;
\draw[copper,line width=0.9pt] (0,0)--(0.6,0)--(1.0,1.3)--(1.9,1.5)--(2.4,0.4)--(2.6,0)--(3.2,-1.0)--(4.1,-0.8)--(4.6,0)--(5.2,0.9)--(6.0,1.2)--(6.6,0.5)--(7.0,0)--(8,0);
\foreach \p in {(0,0),(1.0,1.3),(1.9,1.5),(2.4,0.4),(3.2,-1.0),(4.1,-0.8),(5.2,0.9),(6.0,1.2),(6.6,0.5),(8,0)} \fill[black] \p circle (1.3pt);
\node[below left] at (0,0) {$P(s)$};
\node[below right] at (8,0) {$P(t)$};
\node at (1.55,0.75) {$+$};
\node at (3.65,-0.45) {$-$};
\node at (5.85,0.55) {$+$};
\end{tikzpicture}
\caption{Lemma~\ref{lem:excursion}. A simple polygonal arc meets the line through its ends (dashed) in pieces; between them it makes excursions, each closed by a segment of the line into a simple polygon (shaded). The integral of $y\,dx$ around the arc closed by its chord is the signed sum of the excursion areas. Each excursion contains a partition point (dots) strictly inside, so its polygon lies in the convex hull of the curve over a partition interval, and the odd and even excursions use disjoint intervals.}
\label{fig:excursion}
\end{figure}

\begin{proof}
Cut $P|_I$ at the line through its two ends (Figure~\ref{fig:excursion}). Each component of the arc off the line is an excursion whose ends lie on the line; together with the segment between its ends it bounds a simple polygon, around which $\int y\,dx$ is plus or minus its area. The form $y\,dx$ has a primitive on the line, so the pieces of the arc that lie on the line and the closing segments cancel, and $E_P(I)$ is the sum of these signed areas. A straight segment with both ends on the line lies on the line, so each excursion contains a vertex of $P$ strictly inside its parameter interval. Round each excursion interval out to partition points: its polygon lies in the convex hull of $\gamma$ over the rounded interval, so its area is at most $h$ of that interval. Listing excursions in parameter order, the rounded intervals of the odd-numbered ones have disjoint interiors, since a vertex inside each intervening excursion separates consecutive roundings; the same holds for the even-numbered ones. So the sum of the areas is at most $2\cA(I^+)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:area}}
Choose by Theorem~\ref{thm:BG} Jordan polygons $P_n$ interpolating $\gamma$ with mesh tending to $0$; they converge to $\gamma$ uniformly. By Lemmas~\ref{lem:localsmall} and~\ref{lem:excursion},
\begin{equation}\label{eq:smallE}
\lim_{\delta\to0}\ \limsup_{n\to\infty}\ \sup_{|I|\le\delta}|E_{P_n}(I)|=0 .
\end{equation}
The chord term in $E_{P_n}$ also tends to $0$ uniformly as $|I|\to0$, since the $P_n$ are uniformly bounded and equicontinuous. Hence the functions $F_n(t)=\int_0^t y_{P_n}\,dx_{P_n}$ are equicontinuous on $[0,1]$ (finitely many $n$ do no harm). They vanish at $0$, so they are uniformly bounded, and by Arzelà-Ascoli a subsequence converges uniformly on $[0,1]$. Since $F_n(t+1)=F_n(t)+F_n(1)$, the convergence is locally uniform on $\R$.

It remains to replace each polygon by a $C^1$ embedding, as in Li and Pan~\cite[Lemma~3.1]{LP}. Convolve $P_n$ periodically with a smooth nonnegative kernel of unit mass and small support to get $S$. Then $S\to P_n$ uniformly and $S'\to P_n'$ in $L^1$ as the support shrinks, since $P_n'$ is piecewise constant. At each vertex the two adjacent edge directions are not opposite (otherwise the polygon would retrace an edge), so some linear function increases strictly along both; after enough smoothing it increases strictly along $S$ on a fixed neighbourhood of the vertex, and the same holds near every point inside an edge. A Lebesgue number of this finite cover separates all close parameter pairs, and compactness with uniform convergence separates the others, so $S$ is a $C^1$ embedding with nonzero velocity. The running integrals of $S$ and of $P_n$ differ on one period by at most $\|y_S-y_{P_n}\|_\infty\|x_{P_n}'\|_1+\|y_S\|_\infty\|x_S'-x_{P_n}'\|_1$. Choosing the smoothing for each $n$ so that this and the uniform distance are below $1/n$ gives the sequence required by Definition~\ref{def:LR}. Theorem~\ref{thm:AI} finishes the first claim.

For the second, $h(J)\le\frac\pi4(\diam J)^2\le|\gamma(a)-\gamma(b)|^2$ for some $a,b\in J$, and the pairs chosen in disjoint intervals can be consecutive points of one partition; so $\cA(\gamma)\le V_2(\gamma)^2$, where $V_2$ is the $2$-variation. Also $h(J)\le\operatorname{osc}_Jx\cdot\operatorname{osc}_Jy$, and Hölder's inequality on the finite sums gives $\cA(\gamma)\le V_p(x)V_q(y)$ when $1/p+1/q=1$. Finally, $\cA$ does not depend on the frame, and for a cyclic concatenation only finitely many intervals of a disjoint family straddle a join, each contributing at most $(\diam\gamma)^2$; so a finite concatenation of arcs with finite $\cA$ has finite $\cA$. \qed

\section{A local criterion}\label{sec:local}

A curve with $\cA(\gamma)=\infty$ can still be Liouville regular if the area it spans near any one point is small. The next quantity measures this near a point $a$: it counts only pieces that are not small compared with their distance from $a$. For a point $a$ of the curve and an interval $I$, let
\[
B_a(I)=\sup\sum_j(\diam J_j)^2,
\]
over finite families of closed subintervals $J_j\subseteq I$ with disjoint interiors and $\operatorname{dist}(a,\gamma(J_j))\le 32\diam J_j$.

\begin{proposition}\label{prop:local}
If $\sup\{B_a(I):|I|\le\delta,\ a\in\gamma(I)\}\to0$ as $\delta\to0$, then $\gamma$ is Liouville regular.
\end{proposition}

\begin{proof}
By the proof of Theorem~\ref{thm:area} it suffices to prove \eqref{eq:smallE}. For an interval $I$ whose ends are not partition points, shortening it to its innermost partition points changes $E_{P_n}(I)$ by at most a constant times the largest edge length, which tends to $0$. So let $I$ have partition points $a,b$ as ends; we show
\begin{equation}\label{eq:localE}
|E_{P}(I)|\le C_0\big(B_{\gamma(a)}(I)+B_{\gamma(b)}(I)\big)
\end{equation}
with an absolute constant $C_0$. Write $a,b$ also for the points $\gamma(a),\gamma(b)$. A rigid motion does not change the integral around a closed curve, so put the chord on the $x$-axis; then $E_P(I)=\int_{P|_I}y\,dx$. The arc $P|_I$ lies in the convex hull of $\gamma(I)$, so within distance $R=\diam I$ of $a$ and of $b$.

Let $d(z)=\min(|z-a|,|z-b|)$. For $k\ge0$ put $r=2^{-k}R$ and consider the half-open square cells $o+[0,r/16)^2+(r/16)\mathbb Z^2$, which partition the plane and are nested over $k$. The grid lines of all scales form a countable family, so for almost every origin $o$ no vertex of $P$ lies on a grid line and no edge of $P$ lies along one; fix such an $o$. Then each edge meets the grid lines of one scale near the arc in finitely many points. At scale $k$ keep the cells that meet $\{r\le d\le2r\}$; there are at most an absolute number $N$ of them, as they lie in two discs of radius $3r$. Assign each point of the arc other than its ends to the first scale at which a kept cell contains it. A cell of scale $k$ either lies in a cell kept at an earlier scale or is disjoint from all of them, so the assigned pieces are unions of whole cells and cover the arc except for $a$ and $b$. Since $P$ has finite length and $y$ is bounded on it, $\int_{P|_I}y\,dx$ is the absolutely convergent sum of the integrals over the parts of the arc in the assigned cells.

Take a kept cell $Q$ of scale $k$ and a concentric open disc of radius between $r/5$ and $r/4$, chosen so that its boundary avoids the vertices of $P$ and is not tangent to any edge. The disc lies in $\{r/2<d<3r\}$, and it lies within $3r$ of one end $e\in\{a,b\}$, chosen by a point of $Q$ with $d\le2r$. Each component of $P|_I$ inside the disc that meets $Q$, a \emph{visit}, has closure a simple arc with ends on the circle and diameter at least $r/8$, since $Q$ lies within $r\sqrt2/32$ of the centre.

Each visit contributes at most $C_1r^2$ to $\int y\,dx$ over its part in $Q$. Indeed, close the visit by an arc of the circle, which misses $Q$, to get a simple closed curve. On a vertical segment inside $Q$, generic transversal crossings of this curve alternate between entering and leaving, with opposite signs of $dx$, so every vertical subsegment of $Q$ has signed crossing number $-1$, $0$ or $1$. For generic $x$, write each crossing height as the height $y_0$ of the bottom of $Q$ plus the integral over levels below it; the signed sum of heights is then at most $|y_0|+r/16\le3r+r/16$ in absolute value, because $e$ lies on the axis. Integrating over the width $r/16$ of the cell bounds the contribution by $C_1r^2$.

It remains to charge $r^2$ per visit to $B_a(I)$ or $B_b(I)$. Number the cells at each scale by slots $1,\dots,N$, and fix a slot, an end $e$ and a residue of $k$ modulo $3$. The visits in this group have disjoint parameter intervals, since scales differing by a factor $8$ give disjoint ranges of $d$.
For a visit containing a vertex of $P$, round its interval out to partition points to get $J$; then $\diam J\ge r/8$, because the visit lies in the convex hull of $\gamma(J)$, and $\gamma(J)$ contains a vertex within $3r\le24\diam J$ of $e$. Splitting into odd and even as in Lemma~\ref{lem:excursion}, these visits cost at most $128B_e(I)$.
A visit without a vertex lies in one edge, of length $\ell\ge r/8$, and in one group an edge has at most one visit per scale, the disc being convex. Summing $r^2$ over dyadic $r\le8\ell$ gives at most $\frac{256}3\ell^2$; the edge's interval $J$ has $\diam J\ge\ell$ and contains a vertex within $3r+\ell\le25\diam J$ of $e$, and distinct edges have disjoint interiors, so these visits cost at most $\frac{256}3B_e(I)$.
There are $6N$ groups, which proves \eqref{eq:localE}, and \eqref{eq:smallE} follows from the hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alpha}]
For a short parameter interval $I$ and $u,v\in\gamma(I)$, the arc between them inside $\gamma(I)$ is the smaller one: its diameter tends to $0$ with $|I|$, while the two arcs together have diameter at least $\diam\gamma$. So $\diam\gamma([s,t])\le C|\gamma(s)-\gamma(t)|^\alpha$ for $s<t$ in $I$.

Take a family for $B_a(I)$ and group its intervals by $r\le\diam J<2r$, $r$ dyadic. Each such $\gamma(J)$ lies within $66r$ of $a$ and has range at least $r/\sqrt2$ in one coordinate. Among the lines of that coordinate at spacing $r/8$ through $a$, choose one at distance at least $r/8$ from both extremes of $\gamma(J)$ in that coordinate, and a crossing of it by $\gamma$ between the times of the two extremes. For two selected crossings $u,v$ on the same line from different intervals, the arc between them contains an extreme of one interval, so it has diameter at least $r/8$, and therefore $|u-v|\ge(r/8C)^{1/\alpha}$. The usable part of each line has length at most $132r$ and boundedly many lines occur, so the group has at most $C_2(1+r^{1-1/\alpha})$ intervals and contributes at most $C_3(r^2+r^{3-1/\alpha})$. Since $3-1/\alpha>0$, the sum over dyadic $r\le\diam I$ tends to $0$ with $\diam I$, uniformly in $a$. Proposition~\ref{prop:local} applies.
\end{proof}

\section{A curve outside the known classes}\label{sec:twisted}

The construction twists small discs along one side of a rectangle into coils (Figure~\ref{fig:twisted}). Coils of this kind appear in Asano and Ike's finite-coil non-example~\cite[\S6.2]{AI2} and, for squares at a mirror-symmetric point, in the public research notes~\cite{Hiro}; what is new here is the choice of scales, which keeps a Hölder-type subarc bound while defeating every variation and conformal criterion.

For $m\ge2$ let $R_m=m^{-2}$, $N_m=m^3$ and $c_m=4\sum_{j>m}R_j+2R_m$, a point of the real axis. The closed discs $D_m$ of radius $R_m$ about $c_m$ lie in consecutive vertical strips $[c_m-2R_m,c_m+2R_m]$ inside $[0,4]$ and accumulate only at $0$. Let $\Gamma_0$ be the boundary of the rectangle $(-1,5)\times(-2,0)$, whose top side runs along the real axis through every $D_m$ on a diameter. Define $W$ to be the identity outside the discs and
\[
W(c_m+se^{i\phi})=c_m+se^{i(\phi+\psi_m(s))},\qquad \psi_m(s)=2\pi N_m\min\{1,\,2(1-s/R_m)\},\quad 0\le s\le R_m.
\]
$W$ is a homeomorphism of the plane (its inverse subtracts the same angles), continuous at $0$ because each disc is mapped to itself. Put $\Gamma=W(\Gamma_0)$ and let $\Omega$ be its inner domain, the image of the open rectangle. In the annulus $R_m/2\le s\le R_m$ each half of the diameter of $D_m$ becomes a coil of $N_m$ turns.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0]
\draw[inkmuted,line width=0.3pt] (-0.5,0)--(-0.5,-1.2)--(10,-1.2)--(10,0);
\input{figs/fig3-curve.tex}
\fill[black] (0,0) circle (1.2pt) node[below left] {$0$};
\end{tikzpicture}
\caption{The construction of Section~\ref{sec:twisted}, drawn with fewer and larger discs ($R_m=0.18\cdot2^{-m}$, $N_m=m+2$, $m=1,\dots,5$) so that the coils are visible. In the curve of Theorem~\ref{thm:sep} the discs shrink like $m^{-2}$ and carry $m^3$ turns on each half.}
\label{fig:twisted}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:sep}]
\emph{The subarc bound.} Write $R=R_m$, $N=N_m$, so $N=R^{-3/2}$ and $R/N=R^{5/2}$. Parametrised by distance $s$ from $c_m$, each half of the twisted diameter is $(1+4\pi N)$-Lipschitz, since $|\psi_m(s)-\psi_m(t)|\le(4\pi N/R)|s-t|$. For two of its points at distance $d$ the radial difference is at most $d$, so the arc between them has diameter at most
\[
\min\big(2R,(1+4\pi N)d\big)\le C d^{2/5},
\]
by splitting at $d=R/N$, where $d^{2/5}=R$. For points on opposite halves at radii $s,t$: if $|s-t|\ge R/(8N)$ the whole disc has diameter at most $2(8d)^{2/5}$; otherwise their twist angles differ by at most $\pi/2$, the two radius vectors make an angle of at least $\pi/2$, so $d\ge\max(s,t)$ and the arc through $c_m$ has diameter at most $2d$.
For two points on the top side in different discs, or outside the discs, take the arc in left-to-right order. Let $P$ be an end in a disc and $Q$ the other point. If $d\ge R/2$, the disc costs at most $2R\le4d$. Otherwise $Q$ lies horizontally beyond the end of the diameter facing it, so $P$ is at radius $s\ge R-d$ and its projection towards that end exceeds $R/2$; if $P$ is on the half attached to that end, the portion from $P$ to it has length at most $(1+4\pi N)(R-s)\le(1+4\pi N)d$ and the bound above applies, and if $P$ is on the other half, a positive projection needs a twist of at least $\pi/2$, so $d\ge R-s\ge R/(8N)$ and the whole disc again costs at most $C d^{2/5}$. Between the facing ends the remaining horizontal interval has length at most $d$, and the discs in it project into it, so the middle part has diameter at most $\sqrt2\,d$. Near the corners of the rectangle nothing has changed, and pairs of points away from the diagonal of $\Gamma\times\Gamma$ and away from these local cases have distances bounded below by compactness and injectivity. So $\delta(u,v)\le C|u-v|^{2/5}$ on $\Gamma$, and Theorem~\ref{thm:alpha} applies.

\emph{Variation in every bi-Lipschitz frame.} Let $U$ be a bi-Lipschitz homeomorphism with constant $\Lambda$ for it and its inverse. Close one turn of a coil by the radial segment of length $R/(2N)$ between its ends. The closed turn is simple, since the radius is strictly monotone along it, and it winds once around the open disc of radius $R/2$ about $c_m$. Its image under $U$ surrounds a disc of radius $R/(2\Lambda)$, so it has range at least $R/\Lambda$ in each coordinate, while the image of the closing segment has diameter at most $\Lambda R/(2N)$. So each coordinate has range at least $R/\Lambda-\Lambda R/(2N)\ge R/(2\Lambda)$ on the turn alone, for large $m$. Turns have disjoint parameter intervals; putting the extreme times of one coordinate on each of finitely many turns into one partition shows that on any arc of $\Gamma$ from $0$ into the discs, the squared increments of that coordinate sum to at least
\[
\sum_{m\ge m_0}N_m\Big(\frac{R_m}{2\Lambda}\Big)^2=\frac1{4\Lambda^2}\sum_{m\ge m_0}\frac1m=\infty .
\]
With $U$ the identity this gives infinite $2$-variation, so $\Gamma$ is not rectifiable and is not covered by Li and Pan. The convex hull of each turn contains the disc of radius $R_m/2$, so $\cA(\Gamma)\ge\sum N_m\pi R_m^2/4=\infty$. In a decomposition into finitely many arcs one arc contains such a one-sided arc. Type~(i) of~\cite[Thm~1.6]{AI2} needs a coordinate of finite $p$-variation for some $p<2$, which on a bounded range implies finite $2$-variation; type~(ii) needs a coordinate of bounded variation; both fail in every bi-Lipschitz frame, which excludes type~(iii) with or without area preservation.

\emph{Local monotonicity.} Every neighbourhood of the parameter of $0$ contains whole turns, and no linear function is strictly monotone along a turn that winds around a disc. So $\Gamma$ is not locally monotone in the sense of Stromquist~\cite[Def.~5.10]{AI1}.

\emph{Inner distance.} Fix an interior point $o$; for large $m$ it lies outside $D_m$. The point $c_m-iR_m/4$ is in $\Omega$ and is fixed by $W$. A path in $\Omega$ from $o$ to it has a portion that runs from radius $R_m$ to radius $R_m/2$ about $c_m$ inside the closed annulus (take the first time it reaches radius $R_m/2$ and the last earlier time at radius $R_m$). Pulled back by $W^{-1}$ this portion stays in the open rectangle, below the diameter, so its angle about $c_m$ has a continuous choice in $(-\pi,0)$; the angle of the portion itself is that choice plus $\psi_m(s)$, which increases by at least $2\pi N_m-\pi$. Each increase of the angle by $\pi$ forces a displacement of at least $R_m$, so the path has length at least $(2N_m-1)R_m=2m-m^{-2}$, which is unbounded. If $\varphi:\mathbb D\to\Omega$ were a conformal map with $\sup_\theta\int_r^1|\varphi'(te^{i\theta})|\,dt\to0$ as $r\to1$, as in~\cite[Thm~1.7]{AI2}, radial paths from $\varphi(0)$ would have uniformly bounded length. So $\Gamma$ is outside that theorem, including its Hölder, John and quasicircle cases.
\end{proof}

\section{Monotone spirals}\label{sec:mono}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[xscale=1.05,yscale=1.0]
\draw[->] (0,0)--(12.4,0) node[below] {$t$};
\draw[->] (0,0)--(0,3.6) node[left] {$f$};
\draw[inkmuted,line width=0.8pt] plot[smooth] coordinates {(0.2,3.3) (1.5,2.9) (2.4,2.45) (3.2,2.35) (4.5,2.2) (6.0,2.12) (7.0,1.95) (8.2,1.55) (9.4,1.45) (10.6,1.35) (12.0,1.2)};
\draw[copper,dashed] (1.5,0)--(1.5,2.9); \draw[copper,dashed] (2.4,0)--(2.4,2.45);
\draw[copper,dashed] (6.0,0)--(6.0,2.12); \draw[copper,dashed] (7.0,0)--(7.0,1.95);
\node[below] at (1.5,0) {$t_1$}; \node[below] at (2.4,0) {$t_2$};
\node[below] at (6.0,0) {$t_4$}; \node[below] at (7.0,0) {$t_3$};
\draw[copper,<->,line width=0.8pt] (2.65,2.45)--(2.65,2.9); \node[right,copper] at (2.7,2.7) {\small $d(t_1,t_2)$};
\draw[copper,<->,line width=0.8pt] (7.25,1.95)--(7.25,2.12); \node[right,copper] at (7.3,2.03) {\small $d(t_4,t_3)$};
\end{tikzpicture}
\caption{The comparison behind Theorems~\ref{thm:mono} to~\ref{thm:A2}. By \eqref{eq:alt}, points on the spiral at times $t_1,t_2,t_3,t_4$ with the right angles form a rectangle exactly when the drops $d(t_1,t_2)=f(t_1)-f(t_2)$ and $d(t_4,t_3)$ of the squared radius are equal. The proofs find one placement of the four times where the first drop is larger and a translated placement where it is smaller, and interpolate.}
\label{fig:drops}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:mono}]
We may start at any $t_0\ge t_*$, so it suffices to find a $\theta$-rectangle on $z(t)=\sqrt{f(t)}\,e(t)$, $t\ge t_0$. Write $d(s,t)=f(s)-f(t)\ge0$ for $s\le t$. Fix $0<\delta<1/10$ so small that $(s_2,s_3)\in N$ in Lemma~\ref{lem:local} whenever $s_2,s_3\in[(1-\delta)^3,1]$.

\emph{Integers.} Let $M=6$. Choose integers $K>M+2$ and $n$, and put $L=nK$, so that $n'=\lfloor(L-K)/(K+M+1)\rfloor>(1-\delta)n$; this is possible because $K/(K+M+1)$ can be made larger than $1-\delta$. Enlarge $n$ so that $f(t_0+L)<(1-\delta)f(t_0)$. Put $\ell_1=K+2$ and $\ell_2=K+M-1>\ell_1$, and choose $0<\eta<\delta$ with
\begin{equation}\label{eq:eta}
\frac{2\ell_1}{\ell_2-\ell_1}\,\eta<\delta(1-\eta).
\end{equation}

\emph{A flat stretch.} There is $b>t_0+L$ with $f(b+10L)>(1-\eta)f(b)$; otherwise $f$ would lose a fixed fraction every $10L$ turns and have an exponential upper bound. Let $u$ be the last time in $[t_0,b]$ with $f(u+L)=(1-\delta)f(u)$; it exists because the difference $f(t+L)-(1-\delta)f(t)$ is negative at $t_0$ and positive at $b$. Let $v$ be the first time $\ge b+10L$ with $f(v)=(1-\delta)f(v-L)$, or $v=\infty$. Then every interval of length $L$ in $[u,v]$ loses at most a fraction $\delta$ of its starting value, and so every interval of length at most $3L$ there loses at most a fraction $1-(1-\delta)^3$.

\emph{The first comparison.} Split $[u,u+L]$ into $n$ blocks of length $K$; one of them, $[\sigma,\sigma+K]$, has $d(\sigma,\sigma+K)\ge\delta f(u)/n$. Fit $n'$ consecutive blocks of length $K+M+1$ into $[u+L+K,u+2L]$; their total loss is at most $\delta f(u+L)=\delta(1-\delta)f(u)$, so one of them loses less than $\delta f(u)/n$. Write it as $[\sigma+G,\sigma+P+1]$ with $P=G+K+M$. The offsets are integers, $G\ge2K$ and $P+1\le2L$, and
\begin{equation}\label{eq:first}
d(\sigma,\sigma+K)>d(\sigma+G,\sigma+P+1).
\end{equation}

\emph{The opposite comparison.} Put $x=b+4L$. We claim there is a finite $q\in[x,v]$ with
\begin{equation}\label{eq:second}
d(q-\ell_2,q)>d(q-P-1,q-P+K+1).
\end{equation}
Suppose not. Integrate the reverse inequality over $q\in[x,y+\ell_2]$, for $y\ge x$ with $y+\ell_2\le v$. The left side integrates to $\int_{x-\ell_2}^xf-\int_y^{y+\ell_2}f\ge\ell_2(f(x)-f(y))$. The right side integrates to the difference of the integrals of $f$ over the intervals of length $\ell_1$ starting at $x-P-1$ and at $y+\ell_2-P-1$; the second ends at $y+K-G\le y$, so the difference is at most $\ell_1(f(x-P-1)-f(y))$. Hence $(\ell_2-\ell_1)(f(x)-f(y))\le\ell_1(f(x-P-1)-f(x))\le\ell_1\eta f(b)$, using $b\le x-P-1<x\le b+10L$. If $v=\infty$, let $y\to\infty$: then $(1-\eta)f(b)<f(x)\le\frac{\ell_1}{\ell_2-\ell_1}\eta f(b)$, contradicting~\eqref{eq:eta}. If $v<\infty$, take $y=v-\ell_2$ and put $T=f(x)-f(v-\ell_2)$. The reverse inequality at $q=v$ gives $f(v-\ell_2)-f(v)\le d(v-P-1,v-P+K+1)\le T$, since $[v-P-1,v-P+K+1]\subseteq[x,v-\ell_2]$. So $f(x)-f(v)\le2T\le\frac{2\ell_1}{\ell_2-\ell_1}\eta f(b)<\delta f(x)$ by~\eqref{eq:eta}. But $v-L\ge x$, so $f(v)=(1-\delta)f(v-L)\le(1-\delta)f(x)$, a contradiction.

\emph{Matching angles and radii.} For $(\lambda,e_2,e_3,e_4)\in[0,1]^4$ put
\[
t_1=(1-\lambda)\sigma+\lambda(q-P-e_3),\quad t_2=t_1+K+e_2,\quad t_3=t_1+P+e_3,\quad t_4=t_1+G+e_4 .
\]
All four times lie in $[u,v]$ within a span of $2L$, so $s_j=f(t_j)/f(t_1)\in[(1-\delta)^3,1]$. Consider
\[
F_1=d(t_1,t_2)-d(t_4,t_3),\qquad F_j=e_j-p_j(s_2,s_3)\quad(j=2,3,4).
\]
At $\lambda=0$, \eqref{eq:first} gives $F_1>0$ because $[t_1,t_2]\supseteq[\sigma,\sigma+K]$ and $[t_4,t_3]\subseteq[\sigma+G,\sigma+P+1]$. At $\lambda=1$ we have $t_3=q$, $t_4\le q-\ell_2$, $t_1\ge q-P-1$ and $t_2\le q-P+K+1$, so \eqref{eq:second} gives $F_1<0$. Each $F_j$ is negative at $e_j=0$ and positive at $e_j=1$. By Theorem~\ref{thm:PM} (after reversing the sign of $F_1$) all four vanish at an interior point. There $f(t_1)+f(t_3)=f(t_2)+f(t_4)$, so $s_4=1+s_3-s_2$, and since $K$, $G$, $P$ are integers the angle of $z(t_j)$ exceeds that of $z(t_1)$ by $p_j$ modulo $1$. By Lemma~\ref{lem:local}, read in reverse, the four points form a $\theta$-rectangle.
\end{proof}

\section{Blow-ups of distorted spirals}\label{sec:blowup}

From here on $\Phi$ is a bi-Lipschitz homeomorphism of the plane with constant $\Lambda$: $|p-q|/\Lambda\le|\Phi(p)-\Phi(q)|\le\Lambda|p-q|$. Fix $\theta$ and $k,A,B$ as in Section~\ref{sec:prelim}. We prove Theorem~\ref{thm:A} in the following form, which also serves Theorem~\ref{thm:A2}.

\begin{proposition}\label{prop:blowup}
Let $F$ be a bi-Lipschitz homeomorphism of the plane fixing $0$, let $g$ and $T_n\to\infty$ be as in Theorem~\ref{thm:A}, and let $Z_n$ be continuous paths, each defined on every compact subinterval of $(0,\infty)$ for large $n$, with
\begin{equation}\label{eq:limit}
Z_n(s)=F\big(g(s)\,e(T_ns)\big)+o(1)\qquad\text{uniformly on compact subintervals.}
\end{equation}
Then for all large $n$ the image of $Z_n$ contains a $\theta$-rectangle.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:A} from Proposition~\ref{prop:blowup}]
Suppose a tail misses a $\theta$-rectangle. Put $F_n(z)=(\Phi(c_nz)-\Phi(0))/c_n$. These maps and their inverses are $\Lambda$-Lipschitz and fix $0$, so by Arzelà-Ascoli a subsequence converges locally uniformly, together with the inverses, to a bi-Lipschitz homeomorphism $F$. Then $Z_n(s)=(\Phi(r(T_ns)e(T_ns))-\Phi(0))/c_n$ satisfies \eqref{eq:limit} by \eqref{eq:scaling}, and for large $n$ it uses only times in the tail, a contradiction. For $r(t)=t^{-a}(\log t)^{-b}$ take $c_n=r(T_n)$ and $g(s)=s^{-a}$, since $\log(T_ns)/\log T_n\to1$ locally uniformly.
\end{proof}

For the rest of this section and the next, suppose that along a subsequence the paths $Z_n$ contain no $\theta$-rectangle; we derive a contradiction in Section~\ref{sec:circ}.

\subsection{A singular determinant}
By Rademacher's theorem $F$ is differentiable almost everywhere, with invertible derivative where it is differentiable. For $p\ne0$ such that $F$ is differentiable at $p$, let $L(F(p))$ be the line spanned by $DF(p)Jp$, the image of the tangent to the circle through $p$. Since $F$ maps null sets to null sets, this defines a measurable field of lines almost everywhere; let $n(v)$ be a measurable unit normal to $L(v)$. For almost every pair $(x,y)$, all four points $x,y,z=Ay+Bx,w=By+Ax$ are points where the field is defined by a derivative, because each of the four vertex maps is a surjective linear map and preimages of null sets are null.

\begin{lemma}\label{lem:singular}
For almost every $(x,y)$ the four linear forms on $(X,Y)\in\R^2\times\R^2$
\begin{equation}\label{eq:forms}
n(x)\cdot X,\qquad n(y)\cdot Y,\qquad n(z)\cdot(AY+BX),\qquad n(w)\cdot(BY+AX)
\end{equation}
are linearly dependent.
\end{lemma}

\begin{proof}
Suppose they are independent at a pair $x\ne y$ where all four lines come from derivatives. For each vertex $v$ write $F^{-1}(v)=g(s_v)e(\tau_v)$ and choose integers $j_{v,n}$ with $|j_{v,n}+\tau_v-T_ns_v|\le1$. By~\eqref{eq:limit} and uniform continuity of $g$, the paths $h\mapsto Z_n((j_{v,n}+\tau_v+h)/T_n)$, $|h|\le1$, converge uniformly to $h\mapsto F(g(s_v)e(\tau_v+h))$, a curve through $v$ with nonzero velocity spanning $L(v)$ at $h=0$. In four real variables $h=(h_x,h_y,h_z,h_w)$ consider the map $E$ whose two complex components are $z(h_z)-Ay(h_y)-Bx(h_x)$ and $w(h_w)-By(h_y)-Ax(h_x)$ for the limit curves, and $E_n$ for the actual paths. $E(0)=0$, and $DE(0)$ is invertible: a vector in its kernel gives tangent velocities $X\in L(x)$, $Y\in L(y)$ with $AY+BX\in L(z)$ and $BY+AX\in L(w)$, so the forms \eqref{eq:forms} vanish at $(X,Y)$, hence $X=Y=0$, and then all four velocities and $h$ vanish. On a small closed ball of radius $\rho$, $|h-DE(0)^{-1}E(h)|\le\rho/3$, and $|h-DE(0)^{-1}E_n(h)|\le2\rho/3$ for large $n$. Brouwer's theorem gives a zero of $E_n$ in the ball, that is, a $\theta$-rectangle on $Z_n$ (Lemma~\ref{lem:vertices}), with its four vertices near the distinct points $x,z,y,w$. This contradicts the assumption.
\end{proof}

\section{Rigidity: the limiting loops are circles}\label{sec:rigid}

The aim of this section is to show that Lemma~\ref{lem:singular} forces $|F(p)|=\rho(|p|)$ for an increasing homeomorphism $\rho$, that is, $F$ maps circles about $0$ to circles about $0$. The almost-everywhere field is first given a continuous version, then shown to be $C^2$, then identified by a second-order expansion.

\subsection{Where the field can be recovered}
Expanding the determinant of \eqref{eq:forms} along the first form, write it as $n(x)\cdot C(x,y)$, where $C(x,y)\in\R^2$ depends on the normals at $y,z,w$.

\begin{lemma}\label{lem:cofactor}
$C(x,y)=0$ if and only if $L(z)=A\,L(y)$ and $L(w)=B\,L(y)$, where $A,B$ act as complex multiplications.
\end{lemma}

\begin{proof}
Since $z=A(y+kJx)$ and $w=B(y-k^{-1}Jx)$, the last three forms are $n(y)\cdot Y$, $a\cdot(Y+kJX)$ and $b\cdot(Y-k^{-1}JX)$ with $a=A^{\mathsf T}n(z)$, $b=B^{\mathsf T}n(w)$; and $L(z)=AL(y)$ means $a\parallel n(y)$. If $n(y),a,b$ are all parallel, the three forms span only two dimensions, so $C=0$. Otherwise their $Y$-parts span the plane. In a dependency with coefficients $\gamma,\alpha,\beta$, cancelling the $X$-parts needs $\beta b=k^2\alpha a$ with $\alpha,\beta\ne0$, so $a\parallel b$; the $Y$-part is then $\gamma n(y)+(1+k^2)\alpha a=0$ with $a\not\parallel n(y)$, impossible. So the three forms are independent, and the forms in their span with zero $Y$-part form a space of dimension $1$; some $(e,0)$ is outside the span, and $C\ne0$.
\end{proof}

Call $x$ \emph{exceptional} if $C(x,y)=0$ for almost every $y$. Since $x+A(y-x)=Ay+Bx$, an exceptional point satisfies, for almost every $y$,
\begin{equation}\label{eq:equiv}
L\big(x+A(y-x)\big)=A\,L(y),\qquad L\big(x+B(y-x)\big)=B\,L(y).
\end{equation}

\begin{lemma}\label{lem:contrep}
Near every point that is not exceptional, $L$ agrees almost everywhere with a continuous line field.
\end{lemma}

\begin{proof}
Let $M(x)=\int C(x,y)C(x,y)^{\mathsf T}e^{-|y|^2}\,dy$. The entries are integrals of products of bounded measurable functions of $y$ and of translates of such functions by multiples of $x$ (changing the signs of the normals does not change $CC^{\mathsf T}$), so $M$ is continuous by continuity of translation in $L^1_{\rm loc}$. By Lemma~\ref{lem:singular} and Fubini, for almost every $x$ we have $C(x,y)\in L(x)$ for almost every $y$, so $M(x)$ has rank at most $1$ with range in $L(x)$; by continuity $M$ has rank at most $1$ everywhere. At a point that is not exceptional, $\operatorname{tr}M>0$, so nearby $M/\operatorname{tr}M$ is a continuous rank-one orthogonal projection, equal almost everywhere to the projection onto $L$.
\end{proof}

\begin{lemma}\label{lem:zeroexc}
$0$ is exceptional, and no other point is.
\end{lemma}

\begin{proof}
If $0$ were not exceptional, the continuous version of the field would be close to a fixed line $\ell$ on a small disc about $0$. For almost every small radius $s$, the loop $t\mapsto F(se(t))$ is tangent to the field at almost every $t$, by Fubini in polar coordinates, the chain rule, and the fact that $F$ and $F^{-1}$ preserve null sets. This Lipschitz loop has length at most $2\pi\Lambda s$, so its extent perpendicular to $\ell$ is $o(s)$. But it surrounds $F(B(0,s))\supseteq B(0,s/\Lambda)$, so that extent is at least $2s/\Lambda$, a contradiction.

Suppose $c\ne0$ is exceptional. Composing \eqref{eq:equiv} at $c$ with the inverse of the same relation at $0$ shows that $(1-A)c$ is a period of the field almost everywhere, and conjugating by powers of $A$ gives periods $A^j(1-A)c$ for all $j\ge0$. Since $A$ is not real, $A^j(1-A)c$ and $A^{j+1}(1-A)c$ are linearly independent over $\R$, and since $|A|=(1+k^2)^{-1/2}<1$ they generate lattices of periods with mesh tending to $0$. By continuity of translation in $L^1_{\rm loc}$ the projection field is invariant under every translation, hence constant almost everywhere. Then \eqref{eq:equiv} at $0$ says that multiplication by $A$ fixes a line, which is false because $A$ is not real.
\end{proof}

From now on $L$ denotes the continuous field on $\C\setminus\{0\}$. By continuity, $L(Ay)=AL(y)$ and $L(By)=BL(y)$ for all $y\ne0$, and the forms \eqref{eq:forms} are dependent for all $x,y$ with nonzero arguments. Since $z=A(y+kJx)$ and $w=B(y-k^{-1}Jx)$, dependence means: there is $(X,Y)\ne0$ with $X\in L(x)$, $Y\in L(y)$ and
\begin{equation}\label{eq:member}
Y+kJX\in L(y+kJx),\qquad Y-k^{-1}JX\in L(y-k^{-1}Jx).
\end{equation}

\subsection{The field is twice differentiable}
Measure the distance between lines by the norm of the difference of their orthogonal projections. Let $K=\{1\le|x|\le|A|^{-1}\}$ and let $\omega(h)$ be the largest distance between the lines at two points of $K$ at distance at most $h$. On any fixed closed annulus, close pairs at distance $h$ have lines at distance at most $2\omega(D_0h)$, with $D_0$ depending on the annulus: subdivide at the radii $|A|^j$ crossed by the segment and move each piece into $K$ by a power of $A$, which rotates both lines equally and scales distances boundedly.

\begin{lemma}\label{lem:C2}
$L$ is $C^2$ on $\C\setminus\{0\}$.
\end{lemma}

\begin{proof}
Given $x_0\in K$, Lemma~\ref{lem:zeroexc} gives $y_0$ with nonzero arguments and $C(x_0,y_0)\ne0$. Choose continuous local unit normals at the three other vertices; on small neighbourhoods $C(x,y)$ stays within $|C(x_0,y_0)|/2$ of $C(x_0,y_0)$. For a smooth bump $\psi\ge0$ of integral $1$ supported in the $y$-neighbourhood, the vector $V(x)=\int\psi(y)C(x,y)\,dy$ lies in $L(x)$ (because every $C(x,y)$ does) and has length at least $|C(x_0,y_0)|/2$, so it spans $L(x)$. Its components are finite sums of integrals
\begin{equation}\label{eq:triple}
\int\psi(y)\,f_0(y)\,f_1(y+kJx)\,f_2(y-k^{-1}Jx)\,dy,
\end{equation}
where the $f_i$ are components of the local normals after fixed linear changes of variables. Locally, unit normals are Lipschitz functions of the projection.

\emph{Lipschitz.} Cover $K$ by finitely many such neighbourhoods, which fixes the lower bounds and constants $C_0,D_1\ge1$ such that a change $h$ in $x$ changes each shifted factor in~\eqref{eq:triple} by at most $C_0\omega(D_1h)$. Given $\eps>0$, shrink the neighbourhoods and the supports of the bumps so that each factor is within $\eps$ of a constant, and take a finite subcover; the earlier constants do not change. Expand each product into constants and remainders. Terms with at most one remainder are smooth in $x$: a change of variable moves the dependence onto $\psi$. In terms with at least two remainders, a change $h$ costs at most $C_0\omega(D_1h)$ in one factor times $\eps$ from another. Since the normalised $V$ determines the line Lipschitz-continuously, for small $h$
\[
\omega(h)\le C_\eps h+C_1\eps\,\omega(D_1h),
\]
with $C_1$ independent of $\eps$. Choose $\eps$ with $C_1\eps D_1<1/2$; dividing by $h$ and iterating up to a fixed scale bounds $\omega(h)/h$, since $\omega\le1$. So $L$ is locally Lipschitz.

\emph{Twice differentiable.} With Lipschitz factors, smooth each $f_i$ by convolution; first derivatives of the smoothed factors are uniformly bounded and converge in $L^1_{\rm loc}$. Differentiate~\eqref{eq:triple} twice in $x$. When two derivatives fall on the same shifted factor, write one of them as a derivative in $y$ and integrate by parts onto the other factors or onto $\psi$. Every resulting integral has at most one derivative on each factor, and these integrals converge uniformly on smaller neighbourhoods. So~\eqref{eq:triple} is $C^2$, and normalising $V$ shows that $L$ is $C^2$.
\end{proof}

\subsection{The second-order identity}

\begin{proposition}\label{prop:circles}
$|F(p)|=\rho(|p|)$ for an increasing homeomorphism $\rho$ of $[0,\infty)$.
\end{proposition}

\begin{proof}
The field is not constant, since $L(Ay)=AL(y)$. Choose $y\ne0$ where its derivative is nonzero, rotate so that $L(y)$ is vertical, and write nearby lines as spanned by $(P,1)$ with $P(y)=0$, $DP(y)\ne0$. For small $x\ne0$ let $(u,v)$ span $L(x)$, and put $p=P(y+kJx)$, $q=P(y-k^{-1}Jx)$. Writing $X=\alpha(u,v)$ and $Y=\beta(0,1)$ in~\eqref{eq:member} gives two linear equations with a nonzero solution $(\alpha,\beta)$:
\[
-k(v+pu)\alpha-p\beta=0,\qquad k^{-1}(v+qu)\alpha-q\beta=0 .
\]
Their determinant vanishes, which after multiplying by $k$ reads
\begin{equation}\label{eq:det}
(p+k^2q)\,v+(1+k^2)\,pq\,u=0 .
\end{equation}
Let $\ell(x)=DP(y)Jx$ and $Q(x)=\frac12D^2P(y)[Jx,Jx]$. By Taylor's theorem $p=k\ell(x)+k^2Q(x)+o(|x|^2)$ and $q=-k^{-1}\ell(x)+k^{-2}Q(x)+o(|x|^2)$, so the coefficient of $v$ in~\eqref{eq:det} is $(1+k^2)Q(x)+o(|x|^2)$ and that of $u$ is $-(1+k^2)\ell(x)^2+o(|x|^2)$. Fix $h\ne0$ and let $x=A^jh$ along a sequence $j\to\infty$ with $(A/|A|)^j\to1$. Then $L(x)=(A/|A|)^jL(h)$, so $(u,v)$ can be taken to converge to a vector $(u_h,v_h)$ spanning $L(h)$. Dividing \eqref{eq:det} by $(1+k^2)|A|^{2j}$ and letting $j\to\infty$:
\begin{equation}\label{eq:quad}
Q(h)\,v_h-\ell(h)^2\,u_h=0 \qquad (h\ne0).
\end{equation}
The linear form $\ell$ is not zero. If $Q$ did not vanish on the kernel of $\ell$, then $L(h)$ would be spanned by $(Q(h),\ell(h)^2)$ for every $h\ne0$; this direction is constant along rays and lies in the closed upper half-plane, so it has a continuous angle $\phi\in[0,\pi]$ that is periodic in the angle of $h$. The relation $L(Ah)=AL(h)$ would make $\phi(t+\arg A)-\phi(t)$ a continuous function with values in $\arg A+\pi\mathbb Z$, hence a constant, whose integral over a period is $0$; so $\arg A\in\pi\mathbb Z$, which is false. So $Q$ vanishes on the kernel of $\ell$, and $Q=\ell m$ for a linear form $m$. If $m$ were proportional to $\ell$ the field would be constant on the dense set $\{\ell\ne0\}$. Hence $L(h)$ is spanned by $Mh=(m(h),\ell(h))$ for an invertible real matrix $M$, for all $h\ne0$ by continuity.

Now $MA$ and $AM$ agree projectively, so $MAM^{-1}=cA$ for a real $c$; comparing traces, $c=1$ because $\Re A>0$. A real matrix commuting with $A$ commutes with $J$, so $M$ is multiplication by a complex number $a+ib$. For almost every $s>0$ the Lipschitz loop $\nu(t)=F(se(t))$ satisfies $\nu'=\lambda(t)(a+ib)\nu$ almost everywhere, with $\lambda$ real, bounded and measurable, because $|\nu|$ is bounded below. Over one turn, $\log|\nu|$ returns to its value and the angle of $\nu$ changes by $\pm2\pi$, since the loop surrounds $F(0)=0$ once. So $a\int_0^1\lambda=0$ and $b\int_0^1\lambda=\pm2\pi$; hence $a=0$, and $|\nu|$ is constant. By continuity this holds for every $s$, and since $F$ is a homeomorphism the image of each circle about $0$ is a whole circle about $0$, with radius increasing in $s$.
\end{proof}

\section{The circular case}\label{sec:circ}

We now know that $F$ maps circles about $0$ to circles about $0$. In polar terms the limit loops in~\eqref{eq:limit} have squared radius $f(s)=\rho(g(s))^2$, a continuous decreasing homeomorphism of $(0,\infty)$ onto itself, and their angle advances once per unit of $T_ns$:
\begin{equation}\label{eq:polar}
|Z_n(s)|^2=f(s)+o(1),\qquad \frac{\arg Z_n(s)}{2\pi}=\pm T_ns+O(1)
\end{equation}
uniformly on compact subintervals, for a continuous choice of the argument. (The argument of $F(\rho e(t))$, lifted on a strip of radii, increases by the winding number $\pm1$ per turn, so it differs from $\pm t$ by a bounded periodic function; the error $o(1)$ in \eqref{eq:limit} changes the lift by $o(1)$ because the radii are bounded below.) Reflect if necessary so that the sign is $+$.

\begin{lemma}\label{lem:nosign}
Let $I$ be an open interval with compact closure in $(0,\infty)$, so short that all ratios of values of $f$ on $\bar I$ give points of the neighbourhood $N$ of Lemma~\ref{lem:local}. Let $s_1,\dots,s_4$ and $s_1+h,\dots,s_4+h$ lie in $I$. Then the alternating sums $\Delta(\lambda)=\sum_{j=1}^4(-1)^{j+1}f(s_j+\lambda h)$ at $\lambda=0$ and $\lambda=1$ do not have strictly opposite signs.
\end{lemma}

\begin{proof}
Suppose they do. Write $a_n$ for the lifted argument in turns, with $|a_n(t)-T_nt|\le C'$ near $\bar I$, choose $M>2C'+3$ and let $b_{j,n}$ be the integer nearest to $T_n(s_j-s_1)$. On the box $[0,1]\times[-M,M]^3$ use the times $t_1=s_1+\lambda h$ and $t_j=s_j+\lambda h+e_j/T_n$ for $j=2,3,4$. For large $n$ the normalised squared radii $|Z_n(t_j)|^2/|Z_n(t_1)|^2$ are close to the corresponding ratios of $f$, so Lemma~\ref{lem:local} applies to them. The functions $a_n(t_j)-a_n(t_1)-b_{j,n}-p_j$ differ from $e_j$ by at most $2C'+3/2$, so they are negative on $e_j=-M$ and positive on $e_j=M$; and the alternating sum of the actual squared radii has the strict signs of $\Delta(0)$ and $\Delta(1)$ on the two $\lambda$-faces, by uniform convergence. Theorem~\ref{thm:PM} gives a common zero. There the angles match modulo $1$ and, by the alternating sum, the fourth radius is the one Lemma~\ref{lem:local} requires; so $Z_n$ contains a $\theta$-rectangle, a contradiction. The four times need not be distinct; the rectangle is nondegenerate by Lemma~\ref{lem:local}.
\end{proof}

\begin{lemma}\label{lem:affexp}
Let $f$ be continuous and strictly decreasing on an open interval $I$, and suppose that every point of $I$ has an open neighbourhood $I'\subseteq I$ with the following property: for every $h$, the alternating sum of $f$ at four points of $I'\cap(I'-h)$ and the alternating sum at their translates by $h$ never have strictly opposite signs. Then on $I$ either $f(s)=\alpha+\beta s$ or $f(s)=Ce^{cs}+\alpha$, with real constants.
\end{lemma}

\begin{proof}
Fix a short interval and $h$, and let $U_h(v)=f(f^{-1}(v)+h)$ on the appropriate range. If $v_1+v_3=v_2+v_4$ but $U_h(v_1)+U_h(v_3)\ne U_h(v_2)+U_h(v_4)$, move the first point slightly in the direction that gives the initial alternating sum the sign opposite to the translated one; strict monotonicity allows this, and the translated sum stays nonzero. That contradicts the hypothesis. So $U_h$ preserves equal sums, in particular midpoints, and a continuous midpoint-preserving function is affine. Hence $f(s+h)=a(h)f(s)+b(h)$ with $a(h)>0$, where $a$ and $b$ are continuous for small $h$ (evaluate at two times). Composition gives $a(h+l)=a(h)a(l)$ and $b(h+l)=a(l)b(h)+b(l)$ for small $h,l$. A continuous locally additive function is locally linear, so $a(h)=e^{ch}$. If $c=0$ then $b(h)=\beta h$ and $f$ is affine; otherwise exchanging $h$ and $l$ gives $b(h)=\kappa(a(h)-1)$, and $f(s)=Ce^{cs}+\alpha$ locally. On overlaps the ratio $f''/f'$ (or its absence, in the affine case) and the value and derivative at one point determine the formula, so it is the same on all of $I$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:blowup}]
By Lemmas~\ref{lem:nosign} and~\ref{lem:affexp}, applied on $I=(0,\infty)$, the function $f$ is affine or of the form $Ce^{cs}+\alpha$. Either formula has a finite limit at $0$, while $f(s)\to\infty$ as $s\to0$. This contradiction proves the proposition, and with it Theorem~\ref{thm:A}.
\end{proof}

\section{Proof of Theorem~\ref{thm:A2}}\label{sec:A2}

Translate so that $\Phi(0)=0$, reflect so that $\Phi$ preserves orientation, and suppose a tail of $Z$ misses a $\theta$-rectangle.

\emph{Step 1: all blow-ups are circular.} By hypothesis $r(t+u)/r(t)\to1$ uniformly for bounded $u$ (compare with integer shifts, using monotonicity). For any $c_n\to0$, a subsequence of $\Phi(c_n\cdot)/c_n$ converges to a bi-Lipschitz $F$. The proof of Lemma~\ref{lem:singular} used only that each of four target loops can be approximated by pieces of the curve: for a vertex $v\ne0$ choose $t_{v,n}$ with $r(t_{v,n})=c_n|F^{-1}(v)|$, and $\tau_v$, $j_{v,n}$ as before; the paths $h\mapsto Z(j_{v,n}+\tau_v+h)/c_n$ converge uniformly to $F(|F^{-1}(v)|e(\tau_v+h))$, and the perturbation divided by $c_n$ tends to $0$. So Lemma~\ref{lem:singular} and Section~\ref{sec:rigid} apply, and every such limit $F$ maps circles about $0$ to circles about $0$.

Let $f(t)=\area\Phi(B(0,r(t)))/\pi$. Then $\Lambda^{-2}r(t)^2\le f(t)\le\Lambda^2r(t)^2$, and $f$ is continuous and decreases strictly to $0$. Moreover, uniformly for bounded $u$,
\begin{equation}\label{eq:ratios}
|Z(t)|^2/f(t)\to1,\qquad f(t+u)/f(t)\to1 .
\end{equation}
The first holds because the ratio of the largest to the smallest radius of $\Phi(\partial B(0,s))$ tends to $1$ as $s\to0$ (a sequence violating this would have a non-circular blow-up), $\sqrt{f}$ lies between them, and the perturbation is $o(r)$. The second follows from the first and from $r(t+u)/r(t)\to1$. As in~\eqref{eq:polar}, on each late interval on which the ratio of the extreme values of $f$ is bounded by a fixed constant, a continuous argument $a(t)$ of $Z(t)$ in turns satisfies
\begin{equation}\label{eq:arg}
a(t)=t+c_{\rm int}+O(1)
\end{equation}
with a uniform error and a constant $c_{\rm int}$ depending on the interval: on a strip of one turn, source points are joined by a radial piece and a circular arc of length at most $(1+2\pi)s_{\max}$, whose image stays at distance at least $s_{\min}/\Lambda$ from $0$.

\emph{Step 2: no sign changes.} Fix $\eta>0$ so that ratios in $[e^{-2\eta},e^{2\eta}]$ give points of $N$. For intervals $[a_n,b_n]\to\infty$ with $f(a_n)/f(b_n)\le e^{\eta}$, put $u_n=f/f(a_n)$. Then there are no four times in $[a_n,b_n]$ and a common shift $h_n$ keeping them there such that the alternating sums of $u_n$ before and after the shift have opposite signs bounded away from $0$ along a subsequence. The proof is that of Lemma~\ref{lem:nosign} in the original time unit: corrections $e_j\in[-M,M]$ without division by $T_n$, nearest integers to $s_{j,n}-s_{1,n}$, the angle bound from~\eqref{eq:arg} (the constants cancel), and~\eqref{eq:ratios} to compare squared radii at the corrected times with $u_n$. The corrected times lie within $M+1$ of $[a_n,b_n]$, and by~\eqref{eq:ratios} the ratio of the extreme values of $f$ over this larger interval is at most $e^{2\eta}$ for large $n$, so Lemma~\ref{lem:local} still applies. The size of $h_n$ does not matter.

\emph{Step 3: comparable durations.} Suppose $u_n$, a positive multiple of $f$, decreases from a fixed $U$ to a fixed $V$ with $U/V\le e^{\eta}$ on intervals tending to infinity, and let $t_n(\xi)$ be the time where $u_n=\xi$. We show that for two fixed closed intervals in $(V,U)$ the times $u_n$ spends crossing them have ratio bounded above and below. Call the first $[P,Q]$ and fix $\delta>0$ less than both widths and less than $P-V$. Let $h_n$ be the least time needed to lose $\delta$ from a starting level in $[V+\delta,U]$; it is at most the crossing time of the second interval. From every level in $[V+\delta,U]$ the shift $h_n$ loses at most $\delta$, so the drop $d_n(\xi)=\xi-u_n(t_n(\xi)+h_n)$ is defined for $\xi\in[V+\delta,U]$; it lies in $[0,\delta]$ and equals $\delta$ at some $\xi_n^*$.

We claim $d_n$ is bounded below on $[P,Q]$. If not, take $m_n\in[P,Q]$ with $d_n(m_n)\to0$. Let $\beta=\min(P-V-\delta,U-Q)$ and walk from $m_n$ to $\xi_n^*$ through equally spaced levels $x_0=m_n,x_1,\dots,x_l=\xi_n^*$ with $(U-V)/l<\beta/4$. At a step from $m=x_i$ to $y=x_{i+1}$, the level $z=2m-y+\eps$ lies in $[V+\delta,U]$ when $0<\eps<\beta/l$: for $i=0$ it is within $\beta/4+\eps$ of $m_n\in[P,Q]$, and for $i\ge1$ it is $x_{i-1}+\eps$, where $x_{i-1}$ lies between $m_n$ and $\xi_n^*$ and gives weight at least $1/l$ to $m_n\le U-\beta$. If $d_n(m)\to0$ but $d_n(y)\ge c>0$ along a subsequence, take $\eps<\min(c/2,\beta/l)$: at the times of the levels $y,m,z=2m-y+\eps,m$ the alternating sum of $u_n$ is $\eps$, and after the shift $h_n$ it is $\eps-d_n(y)-d_n(z)+2d_n(m)\le\eps-c+o(1)$. This contradicts Step~2. By induction $d_n(\xi_n^*)\to0$, which is false. So $d_n\ge c'>0$ on $[P,Q]$, each step of length $h_n$ inside it loses at least $c'$, and crossing $[P,Q]$ takes at most $(1+(Q-P)/c')h_n$. Exchanging the intervals gives the other bound.

\emph{Step 4: a limiting time profile.} Let $T(\xi)$ invert $t\mapsto-\log f(t)$ for large $\xi$. Fix $0<\beta<\eta/5$ and put
\[
\tau_n=T((n+1)\beta)-T(n\beta),\qquad S_n(\xi)=\frac{T(n\beta+\xi)-T(n\beta)}{\tau_n}.
\]
For fixed $\xi_1<\xi_2$, $S_n(\xi_2)-S_n(\xi_1)$ is bounded above and away from $0$ for large $n$: subdivide into pieces of length at most $\beta$ and compare each with grid cells of length $\beta$ by Step~3, finitely many times. Also $\tau_n\to\infty$ by~\eqref{eq:ratios}.

The $S_n$ are asymptotically equicontinuous on compact sets. Otherwise there are $\xi_n<\xi_n'$ tending to the same $\xi_0$ with $S_n(\xi_n')-S_n(\xi_n)\ge c>0$. Fix $a>0$ with $2a<\eta$, and consider the band of log-levels $[\xi_0-a,\xi_0+a]$ and its end pieces $[\xi_0-a,\xi_0-a/2]$ and $[\xi_0+a/2,\xi_0+a]$. By the bounds just proved, each end piece is crossed in time between $\kappa\tau_n$ and $C\tau_n$, for fixed $0<\kappa<C$ and large $n$. Put $h_n=\eps\tau_n$ with $\eps<\min(\kappa,c)/2$, and use the levels of $u_n=f/f(T(n\beta+\xi_0-a))$, which run from $1$ to $e^{-2a}$ across the band; the ratio of $f$ over the band is $e^{2a}<e^{\eta}$, so Step~2 applies there. Let $D_n$ be the interval of levels of the band from which the shift $h_n$ stays in the band. It contains every level down to the start of the right end piece, since $h_n$ is less than the time needed to cross that piece, and on $D_n$ the drop $d_n$ is defined and nonnegative. At the level of $\xi_n$ the drop tends to $0$, because $h_n<c\tau_n$ and so the shifted time comes before level $\xi_n'$; this level tends to $e^{-a}$, at a fixed distance from both ends of $D_n$. The left end piece is crossed in time at most $C\tau_n$ while $u_n$ falls by $1-e^{-a/2}$, so among at most $1+C/\eps$ consecutive steps of length $h_n$ covering it, the last one extended to length exactly $h_n$, one has drop at least $(1-e^{-a/2})/(1+C/\eps)$, and its starting level lies in $D_n$. The walk of Step~3 between these two levels, with $D_n$ in place of $[V+\delta,U]$, gives a contradiction. By Arzelà-Ascoli and a diagonal argument, every subsequence has a further subsequence along which $S_n\to S$ locally uniformly on $\R$, with $S$ continuous, strictly increasing, $S(0)=0$ and $S(\beta)=1$.

\emph{Step 5: the profile forces slow growth.} On the open interval $I=S(\R)$, the rescaled functions $e^{n\beta}f(T(n\beta)+\tau_ns)$ converge locally uniformly to $G(s)=\exp(-S^{-1}(s))$, a decreasing map of $I$ onto $(0,\infty)$. Step~2 passes to the limit (rescale the common shift by $\tau_n$), so $G$ satisfies the hypothesis of Lemma~\ref{lem:affexp} on short subintervals, and $G$ is affine or $Ce^{-as}+b$ on $I$. Since $G$ decreases onto $(0,\infty)$, in the affine case $G$ is a decreasing line restricted to where it is positive, and in the exponential case $C,a>0$ and $b\le0$. In both cases $S(\xi)=G^{-1}(e^{-\xi})$ is concave: in the affine case it is a constant minus a positive multiple of $e^{-\xi}$, and in the exponential case $S'(\xi)=e^{-\xi}/(a(e^{-\xi}-b))$ is nonincreasing. Hence
\[
\lim\frac{\tau_{n+1}}{\tau_n}=S(2\beta)-S(\beta)\le S(\beta)-S(0)=1
\]
along the subsequence; as the subsequence was arbitrary, $\limsup\tau_{n+1}/\tau_n\le1$, and $\tau_n\le C_\eps e^{\eps n}$ for every $\eps>0$. On the $n$th time interval $r(t)^p\le\Lambda^pe^{-pn\beta/2}$, and it contains at most $\tau_n+1$ integers. Taking $\eps<p\beta/2$, $\sum_jr(j)^p<\infty$. \qed

\section{Proof of Proposition~\ref{prop:scope}}\label{sec:scope}

We use four facts about Liouville regularity from~\cite{AI2}: restriction to subarcs (Lemma~2.2), the Riemann-Stieltjes primitive $\int y\,dx$ when $x$ has bounded variation (Proposition~3.7), regularity of rectifiable Jordan curves~\cite[Prop.~5.8]{AI1}, and uniqueness of the primitive on a subarc of a Liouville regular Jordan curve of measure zero (Remark~6.4, which rests on~\cite[Rem.~5.6]{AI1}).

Suppose $\gamma$ is Liouville regular with primitive $f$, continuous up to the limit point; a Jordan curve containing $\gamma$ would give such an $f$ by restriction. For a large integer $j$, close the turn $t\in[j,j+1]$ of the source spiral by the radial segment between its ends. This is a rectifiable Jordan curve, because the radius decreases strictly, and it surrounds the open disc of radius $r(j+1)$ once. Its image $C_j$ under $\Phi$ is a rectifiable Jordan curve, hence Liouville regular and of measure zero, and it contains the image turn as a subarc. On that subarc $f-f(j)$ and the Riemann-Stieltjes integral are both Liouville primitives, so they agree: $f(j+1)-f(j)=\int y\,dx$ over the image turn. Green's theorem for rectifiable Jordan curves gives $\oint_{C_j}y\,dx=\pm\area$ of the domain of $C_j$, which contains a disc of radius $r(j+1)/\Lambda$, with one sign for all $j$ because $\Phi$ either preserves or reverses orientation everywhere. The closing segments have images of total length at most $\Lambda\sum_j(r(j)-r(j+1))<\infty$, so their integrals are absolutely summable. Hence $|f(J)-f(j_0)|\ge\pi\Lambda^{-2}\sum_{j_0<j\le J}r(j)^2-O(1)$, which is unbounded if $\sum r(j)^2=\infty$, contradicting continuity of $f$ at the limit point. \qed

\section{A signed criterion for radial arcs}\label{sec:signed}

\begin{proof}[Proof of Proposition~\ref{prop:signed}]
Translate so that $p=0$. A translation by $(x_0,y_0)$ changes the running integral of $y\,dx$ by $y_0$ times the change in $x$, so it preserves Liouville regularity in both directions. Write $z(r)=(x(r),y(r))$ and
\[
P(r)=\tfrac12x(r)y(r)-\pi G(r),\qquad 0<r\le R .
\]
\emph{Away from the centre.} If $\varphi$ is $C^1$, then $y\,dx=\frac12d(xy)-\frac12(x\,dy-y\,dx)$ and $x\,dy-y\,dx=2\pi r^2d\varphi$, while integration by parts gives $G(r)=\int_R^rs^2\,d\varphi(s)$; so the running integral of $y\,dx$ along $z$ from $R$ to $r$ is $P(r)-P(R)$. For continuous $\varphi$ and $0<a<R$, choose $C^1$ functions $\varphi_k\to\varphi$ uniformly on $[a,R]$. The arcs $r e(\varphi_k(r))$ are $C^1$ embeddings (each meets every circle about $0$ once, with radial speed $1$), they converge uniformly to $z$, and by the formula defining $G$ their functions $G_k$ converge uniformly to $G$ on $[a,R]$. So $z([a,R])$ is Liouville regular with primitive $P$.

\emph{Necessity.} Suppose the whole arc is Liouville regular with a primitive $\Pi$, continuous on $[0,R]$. For $0<a<b\le R$ let $\Gamma_{a,b}$ be the Jordan curve formed by $z([a,b])$, its reflection $-z([a,b])$ in the origin, and the two semicircles of radii $a$ and $b$ joining their ends; it is a Jordan curve because $z(r)$ and $-z(r)$ are the only points of the two arcs on the circle of radius $r$, and they are distinct. Each circle of radius in $(a,b)$ meets $\Gamma_{a,b}$ in two points, so $\Gamma_{a,b}$ has measure zero. It is a finite cyclic concatenation of Liouville regular arcs, hence Liouville regular~\cite[Prop.~2.7]{AI2}. By~\cite[Lemmas~2.2 and~2.3]{AI2} the restriction of $\Pi$ is a primitive on the subarc $z([a,b])$, and so is $P$; by uniqueness on a subarc of a Liouville regular Jordan curve of measure zero~\cite[Rem.~6.4]{AI2} they differ by a constant. Hence $P=\Pi+{}$const on $(0,R]$. Since $\Pi$ is continuous at $0$ and $x(r)y(r)\to0$, $G$ has a finite limit.

\emph{Sufficiency.} Suppose $G(r)\to G_0$. For $0<\eps<R$ let $\varphi_\eps$ equal $\varphi$ on $[\eps,R]$ and $\varphi(\eps)$ on $[0,\eps]$, and let $\psi_\eps$ be a $C^1$ function on $[0,R]$ with $|\psi_\eps-\varphi_\eps|\le\eps$. The arc $re(\psi_\eps(r))$, $0\le r\le R$, is a $C^1$ embedding, also at $r=0$, where its derivative is the unit vector $e(\psi_\eps(0))$. It lies within $2\pi R\eps$ of $z_\eps(r)=re(\varphi_\eps(r))$, and $z_\eps$ lies within $2\eps$ of $z$. Its function $G$ differs from $G_\eps$, the function of $\varphi_\eps$, by at most $3R^2\eps$, and $G_\eps$ equals $G$ on $[\eps,R]$ and $G(\eps)$ on $(0,\eps]$, so $G_\eps$ converges uniformly on $(0,R]$ to the continuous extension of $G$ by $G_0$. The running integrals of the approximating arcs, normalised at $r=0$, are $\frac12xy-\pi G_{\psi_\eps}$ minus its value at $0$, and they converge uniformly to $P-P(0)$, where $P$ is extended to $0$ by continuity. This is Liouville regularity~\cite[Defs.~1.2, 1.5]{AI2}.
\end{proof}

For piecewise smooth $\varphi$ the proposition says that the improper integral $\int_{0}^{R}r^2\,d\varphi(r)$ converges. It converges in particular when $|\varphi(r)|=O(r^{-b})$ for some $b<2$.

\section{The sharp turning test}\label{sec:sharp}

Let $m=\omega^{-1}$ near $0$. Writing $\omega(d)^3=\int_0^{\omega(d)}3s^2\,ds$ and exchanging the order of integration,
\begin{equation}\label{eq:fubini}
\int_0^{d_0}\frac{\omega(d)^3}{d^2}\,dd=3\int_0^{\omega(d_0)}s^2\Big(\frac1{m(s)}-\frac1{d_0}\Big)ds .
\end{equation}
On $[R/2,R]$ the integral of $s^2/m(s)$ lies between $7R^3/(24\,m(R))$ and $7R^3/(24\,m(R/2))$. So the integral in Theorem~\ref{thm:sharp} is finite if and only if $\sum_RR^3/m(R)<\infty$, the sum over $R=\kappa2^{-k}$, $k\ge k_0$, for any fixed $\kappa>0$.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}, sufficiency]
Follow the proof of Theorem~\ref{thm:alpha}. There the bound $\delta\le C|u-v|^\alpha$ enters only once: two selected crossings $u,v$ of one line, from different intervals of the group at scale $r$, are joined by an arc of diameter at least $r/8$, which is the smaller of the two arcs once $\diam I$ is small, so $C\omega(|u-v|)\ge r/8$ and $|u-v|\ge m(r/8C)$. The usable part of each line has length at most $132r$, so the group has at most $C_2(1+r/m(r/8C))$ intervals, each of diameter less than $2r$, and contributes at most $C_3(r^2+r^3/m(r/8C))$ to $B_a(I)$. By~\eqref{eq:fubini} the sum over dyadic $r\le\diam I$ tends to $0$ with $\diam I$, uniformly in $a$, and Proposition~\ref{prop:local} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}, necessity]
Fix a small dyadic $R_0$, and for $R=R_02^{-k}$, $k\ge0$, put $N_R=\lfloor R/(32\,m(R))\rfloor$. Define $\varphi$ on $(0,2R_0]$ by $\varphi=0$ on $[R_0,2R_0]$ and, on each band $[R/2,R]$, let $\varphi$ increase linearly by $N_R$ as $r$ decreases from $R$ to $R/2$. The two arms $\pm re(\varphi(r))$, $0\le r\le2R_0$, meet only at $0$ (points of one arm have different radii, and the two arms are opposite at equal radii), and together with a semicircle of radius $2R_0$ they form a Jordan curve $\Gamma$.

On the band $[R/2,R]$ the angle changes at rate $2N_R/R$ turns per unit radius, so across the band $G$ changes by $\int_R^{R/2}r^2\,d\varphi(r)=(2N_R/R)\cdot7R^3/24=7N_RR^2/12$, with the same sign on every band. If the integral of Theorem~\ref{thm:sharp} diverges then $\sum_RN_RR^2=\infty$, since the floors cost at most $\sum_RR^2<\infty$, so $G$ has no finite limit. By Proposition~\ref{prop:signed} one arm is not Liouville regular, and by~\cite[Lemma~2.2]{AI2} neither is $\Gamma$.

It remains to check that $\delta\le C\omega(d)$ on $\Gamma$. Take points at radii $s\ge t$ near $0$, at distance $d$. They are joined, along one arm or through $0$, by an arc of diameter at most $2s$. If $d\ge m(s/2)$ then $2s\le4\omega(d)$. Otherwise $d<m(s/2)\le s/2$, because $\omega(d)\ge d$ gives $m(s)\le s$, so $t\ge s-d>s/2$. Every band met between radii $t$ and $s$ has outer radius at least $s/2$, so there the angle changes at rate at most $2N_R/R\le1/(16\,m(s/2))$ turns per unit radius, and its total change is at most $d/(16\,m(s/2))<1/16$ of a turn. Two points on opposite arms would then be at distance at least $s$, which is impossible, so both lie on one arm, where the angle is monotone. If their angles differ by $\eta$ radians, $|\eta|<\pi/8$, then $d^2=(s-t)^2+4st\sin^2(\eta/2)$, so $s|\eta|\le C_1d$, and every point of the arc between them is within $(s-t)+s|\eta|\le C_2d$ of the outer one. Hence $\delta\le2C_2d\le2C_2\omega(d)$. Away from $0$ the arms are locally Lipschitz in $r$, with $|z(r)-z(r')|\ge|r-r'|$, and the semicircle meets them at right angles, so $\delta=O(d)$ there; compactness handles the remaining pairs.
\end{proof}

\begin{proof}[Proof of the last sentence of Theorem~\ref{thm:sharp}]
Use the same construction with $R=2^{-k}$, $k\ge1$, $N_R=4^k$ on the band $[R/2,R]$, and an outer collar on which $\varphi=0$; the windings may be taken with any signs $\sigma_k=\pm1$, and the proof of $\delta\le Cd^{1/3}$ only uses the total variation of $\varphi$. Indeed, for radii $s\ge t$, if $d\ge s^3/128$ the bound $2s\le Cd^{1/3}$ applies. Otherwise $t>s/2$, the total variation of the angle between radii $t$ and $s$ is at most $16(s-t)/s^3\le16d/s^3<1/8$ turn, so both points are on one arm, and the arc between them stays within $d+2\pi s\cdot16d/s^3=d+32\pi d/s^2\le Cd^{1/3}$ of the outer point because $d<s^3/128$. With all $\sigma_k$ equal, the curve is not Liouville regular by the previous proof.

For the $p$-variation, $p>2$, we adapt the turn-by-turn estimate of Li and Pan~\cite[Example~5.1]{LP}, whose curve is also two spiral arms closed by a circular arc. Traverse one arm from the outside in. The arc in the band of outer radius $R$ has length at most $R/2+2\pi RN_R\le8R^{-1}$, so increments with both ends in that band contribute at most $(2R)^{p-1}\cdot8R^{-1}=O(R^{p-2})$ to a sum of $p$-th powers of increments, and at most one increment starts in that band and ends later, contributing at most $(2R)^p$. Summing over $R=2^{-k}$ gives a bound $C\sum_k2^{-k(p-2)}<\infty$, uniformly over partitions; the semicircle and the junction at $0$ add a bounded amount.
\end{proof}

\begin{remark}\label{rem:alternating}
With alternating signs $\sigma_k=(-1)^k$ in the last construction, the increments of $G$ across successive bands are $\pm7/12$, so the primitive $\frac12xy-\pi G$ stays bounded but takes the values $0$ and $\pm7\pi/12$ alternately at the band boundaries; the curve is not Liouville regular, by Proposition~\ref{prop:signed}, through oscillation rather than growth. With $N_R=\lfloor4^k/k\rfloor$ and alternating signs the series of band increments is an alternating harmonic series up to summable errors, so the curve \emph{is} Liouville regular. That curve has $\delta=o(d^{1/3})$ but $\cA(\Gamma)=\infty$, since each turn's convex hull contains a disc of radius $R/2$; it fails the hypotheses of Theorems~\ref{thm:area} and~\ref{thm:alpha} and, by the argument of Section~\ref{sec:twisted} applied to its turns, of~\cite[Thms~1.6, 1.7]{AI2}. Its regularity comes from cancellation between windings of opposite sense.
\end{remark}

\section{Radial arcs whose winding reverses}\label{sec:radial}

Throughout this section a tail of the arc~\eqref{eq:radial} misses a $\theta$-rectangle; we show that the arc is Liouville regular. After a translation and a scaling, which preserve rectangle types and turning bounds, the tail is $z(r)=re(\varphi(r))$, $0<r\le1$.

\subsection{A reflection identity}
The next lemma is local and also applies after affine changes of variable. Suppose that $D$ is an open interval and that, for every compact $K\subset D$ and all $n\ge n_0(K)$, the path contains the points
\begin{equation}\label{eq:profile}
\sqrt{u_n(v)}\;e\big(b_n+M_nF_n(v)\big),\qquad v\in K,
\end{equation}
depending continuously on $v$, where $u_n$ is affine and positive on $K$, $b_n\in\R$, $M_n\to+\infty$, and $F_n\to F$ locally uniformly on $D$, with $F_n$ continuous where defined and $F$ continuous. Call a bounded open interval $W$ with closure in $D$ \emph{admissible} if for all large $n$ every triple of ratios $u_n(v_2)/u_n(v_1),u_n(v_3)/u_n(v_1)$ with $v_i\in W$ lies in the neighbourhood $N$ of Lemma~\ref{lem:local}. We assume every point of $D$ lies in an admissible interval.

A \emph{strict passage} of height $h\ne0$ is a pair $(a,b)$ of points of $D$ with $F(b)=F(a)+h$ such that $F$ takes values strictly between $F(a)$ and $F(b)$ at every point strictly between $a$ and $b$. The order of $a$ and $b$ on the line is not prescribed.

\begin{lemma}\label{lem:reflect}
Let $(a,b)$ and $(c,d)$ be strict passages of the same height $h$, and let $W$ be an admissible interval containing $a,b,c,d$ and every $v_1+v_3-v_2$ with $v_1,v_3$ between $a$ and $b$ and $v_2$ between $c$ and $d$. Then
\begin{equation}\label{eq:reflect}
F(2b-d)-F(2a-c)=h .
\end{equation}
\end{lemma}

\begin{proof}
Exchanging the ends of both passages replaces $h$ by $-h$ and leaves~\eqref{eq:reflect} unchanged, so let $h>0$. Suppose~\eqref{eq:reflect} fails and choose $q_4$ strictly between $F(2a-c)$ and $F(2b-d)-h$. Put $q_1=q_3=F(a)$, $q_2=F(c)$, and let $k_i$ be an integer nearest to $M_nq_i$. Parametrise each passage linearly from its first point to its second by $[0,1]$, so that $v_1$ and $v_3$ run over the first passage and $v_2$ over the second, put $v_4=v_1+v_3-v_2\in W$ and $u_i=u_n(v_i)$; then $u_4=u_1+u_3-u_2$, as $u_n$ is affine. Let $p_j=p_j(u_2/u_1,u_3/u_1)$ be the functions of Lemma~\ref{lem:local}, with $p_1=0$, and for $t\in[\eps,h-\eps]$ consider
\[
H_i=F_n(v_i)-t-(k_i+p_i)/M_n,\qquad i=1,2,3,4 .
\]
At a common zero the four points~\eqref{eq:profile} have squared radii $u_i$ with $u_1-u_2+u_3-u_4=0$ and angles $b_n+M_nt+k_i+p_i$, so by Lemma~\ref{lem:local}, read in reverse, they form a $\theta$-rectangle, which is impossible.

Since $p_i/M_n\to0$ and $|k_i/M_n-q_i|\le1/(2M_n)$, for fixed small $\eps>0$ and large $n$ the function $H_1$ is negative where $v_1$ is the first point of its passage and positive where it is the second, and likewise $H_2$ in $v_2$ and $H_3$ in $v_3$. On the face $t=\eps$, at points where $H_1=H_2=H_3=0$, the value of $H_4$ is close to $F(2a-c)-q_4$; on the face $t=h-\eps$ it is close to $F(2b-d)-h-q_4$. These have strictly opposite signs. To see the first claim, note that a sequence of such points with $\eps\to0$ and $n\to\infty$ has a convergent subsequence, whose limit has $F(v_1)=F(v_3)=F(a)$ and $F(v_2)=F(c)$; strictness forces $v_1=v_3=a$ and $v_2=c$, so $v_4\to2a-c$. The second claim is the same with $b,d$.

Change the sign of $H_4$ if necessary so that it is negative at those points of the first face, and replace it by $H_4+L(2t-h)(H_1^2+H_2^2+H_3^2)$. This has the same common zeros with $H_1,H_2,H_3$. On the closed part of each $t$-face where $H_4$ has the wrong sign or vanishes, $H_1^2+H_2^2+H_3^2$ has a positive minimum, so for fixed large $n$ some finite $L$ gives the new fourth function strict signs on both $t$-faces. Theorem~\ref{thm:PM} gives a common zero, a contradiction.
\end{proof}

\subsection{Profiles satisfying the identity}

\begin{lemma}\label{lem:classify}
Under the hypotheses of Lemma~\ref{lem:reflect}, on the interval $D$ the function $F$ is constant, or nonconstant affine, or of the form $A+B\log|v-C|$ with $B\ne0$ and $C\notin D$.
\end{lemma}

\begin{proof}
Work first on an open interval $U$ whose closure, together with all $v_1+v_3-v_2$ with $v_i\in\bar U$, lies in an admissible interval. Then~\eqref{eq:reflect} holds for any two strict passages in $\bar U$ of equal height whose reflected points lie in $\bar U$.

\emph{Step 1. No closed subinterval $K=[l,r]$ of $U$ has both $F(l)$ and $F(r)$ strictly between $\min_KF$ and $\max_KF$.} Suppose $K$ does, and let $\Omega=\max_KF-\min_KF$. The values of $F$ at its local extrema in the interior of $K$ form a countable set, since each is an extreme value on some interval with rational ends. Choose $0<h<\Omega$ outside the countable set of differences of two such values, and so close to $\Omega$ that every pair $x,y\in K$ with $|F(y)-F(x)|=h$ lies at distance at least some $\mu>0$ from $l$ and $r$; this is possible because $F(l)$ and $F(r)$ are strictly inside $(\min_KF,\max_KF)$. Among pairs in $K$ with $F(b)-F(a)=h$, or $F(a)-F(b)=h$, take one with $|b-a|=\ell$ smallest, and replace $F$ by $-F$ if needed so that $F(b)-F(a)=h$. A shortest pair is a strict passage, since a repeated or overshooting value strictly between $a$ and $b$ would give a shorter pair. By the choice of $h$, either $a$ is not a local minimum of $F$ or $b$ is not a local maximum. In the first case there are $x_j\to a$ with $F(x_j)<F(a)$, all on the side of $a$ away from $b$, because next to $a$ on the side of $b$ the values exceed $F(a)$. Let $d_j$ be the first point from $a$ towards $b$ with $F(d_j)=F(x_j)+h$, and $c_j$ the last point from $x_j$ towards $a$ with $F(c_j)=F(x_j)$. For large $j$, $(c_j,d_j)$ is a strict passage of height $h$, distinct from $(a,b)$, with $c_j\to a$ and $d_j\to b$. The second case is the first for the reversed parameter and $-F$. Apply~\eqref{eq:reflect} to $(a,b)$ and $(c_j,d_j)$: the points $2a-c_j$ and $2b-d_j$ form a pair with difference $h$, of length $2\ell-|d_j-c_j|$, which is at least $\ell$ by minimality; since also $|d_j-c_j|\ge\ell$, equality holds and $(c_j,d_j)$ is the translate of $(a,b)$ by some $\tau\ne0$. Applying~\eqref{eq:reflect} to two consecutive translates gives the next one, again a shortest pair and hence a strict passage, as long as it stays in $K$. The translates by $\tau,2\tau,3\tau,\dots$ eventually come within $|\tau|<\mu$ of an end of $K$, a contradiction.

\emph{Step 2. No up-down-up pattern.} Suppose $x_1<x_2<x_3<x_4$ in $U$ with $F(x_1)<F(x_2)>F(x_3)<F(x_4)$. Let $P$ be a maximum point of $F$ on $[x_1,x_3]$, so $x_1<P<x_3$, and $Q$ a minimum point on $[P,x_4]$, so $P<Q<x_4$ and $F(Q)<F(P)$. Choose $l\in(x_1,P)$ with $F(l)$ strictly between $\max(F(x_1),F(Q))$ and $F(P)$, and $r\in(Q,x_4)$ with $F(r)$ strictly between $F(Q)$ and $\min(F(P),F(x_4))$. On $[l,r]$ both end values are strictly between the minimum and the maximum, contrary to Step~1. Applied to $-F$, this also excludes down-up-down.

\emph{Step 3. A monotone stretch with a flat piece is constant.} Suppose, after reversing the parameter or the sign if needed, that $F$ is constant on $[b-w,b]$ and nondecreasing on $[b,b+w]$ with $F>F(b)$ on $(b,b+w]$. Choose $0<\eta<w$ and $e\in(b,b+\eta)$ with $2(e-b)<w$, such that some point of $(e,b+\eta)$ has a value above $F(e)$. For small $h>0$ let $d$ be the first point after $b$ with $F(d)=F(b)+h$, and let $(c,f)$ be the strict passage from the last point $c$ before the first hit $f$ of $F(e)+h$ with $F(c)=F(e)$; then $e\le c<f<b+\eta$, and $d\to b$ as $h\to0$. Both $(b,d)$ and $(c,f)$ are strict passages of height $h$, and both $2b-c$ and $2d-f$ lie in $(b-w,b)$ for small $h$. Then~\eqref{eq:reflect} gives $F(2d-f)-F(2b-c)=h\ne0$, while both points lie where $F$ is constant.

\emph{Step 4. $F$ is constant or strictly monotone on $U$.} If $F$ is monotone on $U$ it is constant or strictly monotone, by Step~3. Otherwise there are $x<y<z$ in $U$ with $F(y)>\max(F(x),F(z))$ or $F(y)<\min(F(x),F(z))$; take the first case, the second being the same for $-F$. Let $P$ be a maximum point of $F$ on $[x,z]$. On $[x,P]$ the function $F$ is nondecreasing, since a strict decrease there, followed by the rise to $P$ and the fall to $z$, would be a down-up-down or up-down-up pattern excluded by Step~2; likewise it is nonincreasing on $[P,z]$. By Step~3 both pieces are strictly monotone. Take levels just below $F(P)$, attained at $a<P<c$ close enough to $P$ that $2a-c\in[x,P)$. The pairs $(a,P)$ and $(c,P)$ are strict passages of the same height, and~\eqref{eq:reflect} gives $F(P)-F(2a-c)=F(P)-F(a)$, so $F(2a-c)=F(a)$, contradicting strict increase on $[x,P]$.

\emph{Step 5. Globally.} If $F$ is constant on one such $U$ it is constant on every overlapping one, and otherwise the directions of strict monotonicity agree on overlaps; since $D$ is connected, $F$ is constant or strictly monotone on $D$. In the second case change the sign so that $F$ decreases, and let $g=F^{-1}$, continuous and strictly decreasing on the open interval $F(D)$. Take a short interval $Y$ of levels with $g(Y)$ inside one $U$, levels $s,t$ and $h>0$ with $s,t,s+h,t+h\in Y$, and put $a=(g(s)+g(t))/2$, $c=g(s)$, $b=g(F(a)+h)$, $d=g(s+h)$. Then $(a,b)$ and $(c,d)$ are strict passages of height $h$, since $F$ is strictly monotone, and~\eqref{eq:reflect} gives $F(2b-d)=F(2a-c)+h=t+h$, so $2b-d=g(t+h)$. In terms of $\psi(y)=g(F(y)+h)$ this reads $\psi(g(s))+\psi(g(t))=2\psi\big((g(s)+g(t))/2\big)$: the continuous increasing map $\psi$ preserves midpoints, hence is affine with positive slope, and $g(y+h)=\alpha_hg(y)+\beta_h$ with $\alpha_h>0$ for levels $y$ near $Y$. The same holds for $h<0$ by inversion. So the alternating sum of $g$ at four nearby levels is multiplied by $\alpha_h>0$ under a common shift of the levels, and never changes strict sign. Lemma~\ref{lem:affexp} shows that $g$ is affine or of the form $Ce^{cs}+\alpha$ on $F(D)$, and inverting, $F$ is affine or $A+B\log|v-C|$ with $C\notin D$.
\end{proof}

\subsection{Growth of the angle}

\begin{lemma}\label{lem:growth}
If a tail of~\eqref{eq:radial} with a power turning bound misses a $\theta$-rectangle, then $|\varphi(r)|=O(r^{-a})$ as $r\to0$, for every $a>0$.
\end{lemma}

\begin{proof}
Use the normalised tail, and put $x=-\log r$ and $f(x)=\varphi(e^{-x})$ for $x\ge0$. Let $K=1/\alpha-1\ge0$. We first show that for $x\ge0$ and $0<t\le1$,
\begin{equation}\label{eq:count}
|f(x+t)-f(x)|\le1+C_1e^{Kx}t .
\end{equation}
Starting at radius $e^{-x}$ and moving inwards, let $\rho_0=e^{-x}>\rho_1>\dots>\rho_k\ge e^{-x-t}$ be the radii at which the angle first reaches $f(x)\pm1,f(x)\pm2,\dots,f(x)\pm k$, the sign being that of $f(x+t)-f(x)$; then $k\ge|f(x+t)-f(x)|-1$. Between $\rho_{i-1}$ and $\rho_i$ the arc passes through the opposite ray, so it has diameter at least $e^{-x-1}$, while its ends lie on one ray at distance $\rho_{i-1}-\rho_i$. The turning bound gives $\rho_{i-1}-\rho_i\ge(e^{-x-1}/C)^{1/\alpha}=c_1e^{-x/\alpha}$, and the sum of these gaps is at most $e^{-x}-e^{-x-t}\le e^{-x}t$. So $k\le e^{-x}t/(c_1e^{-x/\alpha})$, which is~\eqref{eq:count}.

Suppose the lemma fails for some $a>0$. Choose $0<\beta<1$ with $K\beta<a$ and $B>\max(K,a)$, and put
\[
H(x)=\max_{0<t\le1}\frac{\big(|f(x+t)-f(x)|-1\big)_+}{t^\beta}.
\]
By~\eqref{eq:count} the quotient is at most $C_1e^{Kx}t^{1-\beta}$, so it extends continuously by $0$ to $t=0$, locally uniformly in $x$; hence $H$ is continuous and $H(x)\le C_1e^{Kx}$. If $H(x)\le C_2e^{ax}$ for all $x$, then $|f(x+1)-f(x)|\le1+C_2e^{ax}$ and summing over unit steps gives $|f(x)|=O(e^{ax})$, that is $|\varphi(r)|=O(r^{-a})$; so $H(x)e^{-ax}$ is unbounded. For each integer $n$ let $x_n$ maximise $H(x)w_n(x)$ on $[0,\infty)$, where $w_n(x)=e^{-ax}$ for $x\le n$ and $w_n(x)=e^{-an-B(x-n)}$ for $x\ge n$; the product tends to $0$ at infinity because $B>K$. Its maximum tends to infinity with $n$, so $x_n\to\infty$ and $H(x_n)e^{-ax_n}\to\infty$. Since $\log w_n$ has slopes $-a$ and $-B$, comparison with the maximum gives
\begin{equation}\label{eq:wratio}
\frac{H(x_n+s)}{H(x_n)}\le e^{as}\ (s\le0),\qquad\frac{H(x_n+s)}{H(x_n)}\le e^{Bs}\ (s\ge0).
\end{equation}
Let $\ell_n\in(0,1]$ attain the maximum defining $H(x_n)$ and $M_n=H(x_n)\ell_n^\beta$, so $|f(x_n+\ell_n)-f(x_n)|=1+M_n$. The increment exceeds $1$, so $k\ge1$ in the proof of~\eqref{eq:count} and $\ell_n\ge e^{-Kx_n}/C_1$; hence $M_n\ge H(x_n)e^{-K\beta x_n}/C_1^\beta\to\infty$ because $K\beta<a$. Pass to a subsequence with $\ell_n\to\ell\in[0,1]$ and put
\[
L_n(t)=\frac{f(x_n+\ell_nt)-f(x_n)}{M_n}.
\]
For $s<t$ with $\ell_n(t-s)\le1$, the definition of $H$ at $x_n+\ell_ns$ and~\eqref{eq:wratio} give
\begin{equation}\label{eq:Lholder}
|L_n(t)-L_n(s)|\le M_n^{-1}+e^{a\ell_ns}(t-s)^\beta\ (s\le0),\qquad |L_n(t)-L_n(s)|\le M_n^{-1}+e^{B\ell_ns}(t-s)^\beta\ (s\ge0).
\end{equation}
So the $L_n$ are eventually defined, bounded and asymptotically equicontinuous on each compact interval, and a diagonal subsequence converges locally uniformly to a continuous $L$ on $\R$ with $L(0)=0$ and $|L(1)|=1$.

\emph{Case $\ell=0$.} By~\eqref{eq:Lholder}, $|L(t)-L(s)|\le|t-s|^\beta$ for all $s,t$. Put $u_n(v)=e^{-2x_n}(1-2\ell_nv)$ and $t_n(v)=-\log(1-2\ell_nv)/(2\ell_n)$, so that the point of the arc at radius $\sqrt{u_n(v)}$ is $\sqrt{u_n(v)}\,e\big(f(x_n)+M_nL_n(t_n(v))\big)$. For each compact $K$, once $n$ is large these are defined for $v\in K$, with $u_n>0$ and radius at most $1$, because $\ell_n\to0$ and $x_n\to\infty$; on compact sets $t_n(v)\to v$ uniformly and the ratios of the $u_n$ tend to $1$ uniformly, so every bounded interval is admissible, and $F_n(v)=L_n(t_n(v))\to L(v)$ locally uniformly. Lemma~\ref{lem:classify} applies on $D=\R$. The logarithmic form needs a point $C$ outside $D=\R$, so it cannot occur; a nonconstant affine function violates the Hölder bound at large $|t-s|$, as $\beta<1$; and $|L(1)-L(0)|=1$ rules out a constant. This is a contradiction.

\emph{Case $\ell>0$.} For $s\le-1/\ell_n$ and $t-s=1/\ell_n$,~\eqref{eq:Lholder} gives $|L_n(t)-L_n(s)|\le M_n^{-1}+e^{a\ell_ns}\ell_n^{-\beta}$, so the limit $L$ has a finite limit at $-\infty$. Put $D=(0,\infty)$, $u_n(v)=e^{-2x_n}v$ and $t_n(v)=-\log v/(2\ell_n)$. For each compact $K\subset(0,\infty)$ the radii $e^{-x_n}\sqrt v$, $v\in K$, are at most $1$ once $n$ is large, and short intervals about each $v>0$ are admissible, and $F_n(v)=L_n(t_n(v))\to F(v)=L(-\log v/(2\ell))$ locally uniformly. This $F$ is not constant, as $F(1)=0$ and $|F(e^{-2\ell})|=1$, and it has a finite limit as $v\to\infty$. Neither a nonconstant affine function nor $A+B\log|v-C|$ with $C\le0$ has one, contradicting Lemma~\ref{lem:classify}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:radial}]
If a tail of the arc misses a $\theta$-rectangle, Lemma~\ref{lem:growth} with $a=1$ gives $|\varphi(r)|\le C/r$ near $0$, so $r^2\varphi(r)\to0$ and $\int_0^R2s|\varphi(s)|\,ds<\infty$. Then $G$ has a limit and the arc is Liouville regular by Proposition~\ref{prop:signed}. This proves the first statement. For the second, suppose such a Jordan curve misses a $\theta$-rectangle. Then every radial arc in its decomposition misses it on every tail, so each is Liouville regular; the curve is a finite cyclic concatenation of Liouville regular arcs, hence Liouville regular~\cite[Prop.~2.7]{AI2}, and Theorem~\ref{thm:AI} gives a $\theta$-rectangle on it, a contradiction.
\end{proof}

\section{Slow turns under distortion}\label{sec:ratio}

The proof of Theorem~\ref{thm:ratio} rests on a polar version of the comparison behind Theorem~\ref{thm:mono}, in which the radius is known only up to a small relative error and the angle only up to a bounded error.

\begin{lemma}\label{lem:polar}
Fix $\theta$ and $C\ge1$. There is $\gamma=\gamma(C,\theta)>0$ with the following property. Let $f$ be positive, continuous and nonincreasing on $[t_*,\infty)$ with $f\to0$ and no bound $f(t)\le C'e^{-ct}$, $C',c>0$, and let $W$ be a continuous path in $\C\setminus\{0\}$ with a continuous argument $a(t)$, in turns, such that
\begin{equation}\label{eq:argbound}
|a(v)-a(u)-(v-u)|\le C\qquad\text{whenever }u\le v\text{ and }f(u)\le2f(v).
\end{equation}
If $\limsup_{t\to\infty}\big||W(t)|^2/f(t)-1\big|<\gamma$, then every tail of $W$ contains a $\theta$-rectangle.
\end{lemma}

\begin{proof}
Suppose not. Then there are examples $(f_n,W_n)$ satisfying the hypotheses, each with a tail that misses a $\theta$-rectangle and on which $\big||W_n|^2/f_n-1\big|\le1/n$; restrict each to that tail, starting at $t_0=t_0(n)$. We may take $f_n$ strictly decreasing: replacing $f_n(t)$ by $f_n(t)(1+n^{-1}e^{-(t-t_0)})$ only increases the ratios $f_n(u)/f_n(v)$ for $u\le v$, so~\eqref{eq:argbound} still holds, and the relative error stays $O(1/n)$. Below we drop the index $n$ where it causes no confusion. Choose $1<R_*<2$ such that whenever four values of $f$ have ratio of largest to smallest at most $R_*$, the normalised squared radii $|W(t_j)|^2/|W(t_1)|^2$ give points of the neighbourhood $N$ of Lemma~\ref{lem:local} for all large $n$. Fix $M>C+3$.

\emph{The moving window test.} Let $d_1=0,d_2,d_3,d_4$ be real offsets, $m_j$ an integer nearest to $d_j$, and for $\lambda\in[0,1]$ and $|e_j|\le M$ ($e_1=0$) let $t_j=b+d_j+e_j$, where $b=b(\lambda,e_2,e_3,e_4)$ is continuous. Suppose that on this box the times lie in the tail and the four values $f(t_j)$ have ratio at most $R_*$. Then it is impossible that, for a fixed $c>0$ and infinitely many $n$, the alternating sum $\Delta=f(t_1)-f(t_2)+f(t_3)-f(t_4)$ is at least $c\max_jf(t_j)$ on the face $\lambda=0$ and at most $-c\max_jf(t_j)$ on the face $\lambda=1$, or the reverse. Indeed the alternating sum of the actual squared radii $|W(t_j)|^2$ then has the same strict signs on the two faces for large $n$, and by~\eqref{eq:argbound} the three functions $a(t_j)-a(t_1)-m_j-p_j(s_2,s_3)$, with $s_i=|W(t_i)|^2/|W(t_1)|^2$, differ from $e_j$ by at most $C+3/2$, so they are negative on $e_j=-M$ and positive on $e_j=M$. Theorem~\ref{thm:PM} gives a common zero, where the four points form a $\theta$-rectangle by Lemmas~\ref{lem:alt} and~\ref{lem:local}. The radii at the two faces may differ by an unbounded factor; only each window is constrained.

Let $B_n=\sup_{L>0}\limsup_{t\to\infty}\big(1-f_n(t+L)/f_n(t)\big)\in[0,1]$, and pass to a subsequence along which $B_n$ converges.

\emph{Case 1: $B_n\to0$.} Move $t_0$ forward so that, for times in the tail, shifts by at most $2M+2$ change $f$ by a relative $o(1)$ as $n\to\infty$. Fix $q=e^{-\beta}$ with $\beta>0$ so small that $q^{-3}<R_*$, and choose $N=N_n\ge n$ with $f(t_0'+N)<qf(t_0')$, where $t_0'=t_0+2M+2$. For $P=N$ and $P=2N$ let $T_P$ be the last time at which $f(t+P)=qf(t)$. It exists because the ratio $f(t+P)/f(t)$ is below $q$ at $t_0'$ and, as $B_n<1-q$ for large $n$, exceeds $q$ for all large $t$. Then
\begin{equation}\label{eq:lastcross}
qf(t)\le f(t+P)\le f(t)\qquad(t\ge T_P),
\end{equation}
and $T_N\le T_{2N}$: otherwise at $t=T_N>T_{2N}$ we would have $f(t+2N)\le f(t+N)=qf(t)$, although the ratio for $2N$ exceeds $q$ after its last crossing.

We claim that $f(T_P+sP)/f(T_P)\to q^s$ uniformly for $s\in[0,1]$. Fix an integer $m\ge1$, put $h=P/m$, $T=T_P$, and $U_n(v)=f\big(f^{-1}(vf(T))+h\big)/f(T)$ for $0<v\le1$. By~\eqref{eq:lastcross}, $qv\le U_n(v)\le v$, and $U_n$ is increasing. By a diagonal argument over the rationals and then over the at most countably many jumps of a monotone limit, a subsequence converges pointwise on $(0,1]$ to a nondecreasing $U$. On every interval of levels whose largest-to-smallest ratio is less than $1/q$, if $v_1+v_3>v_2+v_4$ then
\begin{equation}\label{eq:Umonotone}
U(v_1)+U(v_3)\ge U(v_2)+U(v_4).
\end{equation}
Otherwise apply the moving window test to the times $\tau_j=f^{-1}(v_jf(T))$, with $d_j=\tau_j-\tau_1$ and $b=\tau_1+\lambda h$: by~\eqref{eq:lastcross} the ratio over each window is at most $q^{-2}(1+o(1))<R_*$, the corrections change $f$ by a relative $o(1)$, and the alternating sums at the two faces tend, after division by $f(T)$, to $v_1-v_2+v_3-v_4>0$ and $U(v_1)-U(v_2)+U(v_3)-U(v_4)<0$. Next, $U$ is continuous: let $a<b$ tend to a point $v$ with $a\le v\le b$ (so $b=v$ if $v=1$), and let $w<v$ be a nearby point of continuity of $U$; then~\eqref{eq:Umonotone} for $a+(w+2(b-a))>b+w$ gives $U(b)-U(a)\le U(w+2(b-a))-U(w)\to0$, so $U$ has no jump at $v$. Approaching equal sums $v_1+v_3=v_2+v_4$ through strict ones now gives $U(v_1)+U(v_3)=U(v_2)+U(v_4)$, so $U$ preserves midpoints locally and is affine on $(0,1]$. The bounds $qv\le U(v)\le v$ force $U(v)=c_qv$ for a constant $c_q$. Monotone functions converging pointwise to a continuous limit converge uniformly on compact intervals, so the iterates converge: $U_n^m(1)\to c_q^m$. But $U_n^m(1)=f(T+P)/f(T)=q$ exactly, so $c_q=q^{1/m}$ on every subsequence, and $U_n^k(1)=f(T+kP/m)/f(T)\to q^{k/m}$. Monotonicity in $s$ gives the claim.

Now take $d>0$ small and $l=d+\frac32d^2$ with $2d+l<\beta$, and the offsets $(0,d,2d+l,2d)N/\beta$. By the claim, at $b=T_N$ the alternating sum divided by $f(T_N)$ tends to
\[
1-e^{-d/c}-e^{-2d/c}\big(1-e^{-l/c}\big)=\Big(\frac2{c^2}-\frac3{2c}\Big)d^2+O(d^3)
\]
with $c=1$, and at $b=T_{2N}$ to the same expression with $c=2$, since an offset $xN/\beta$ is $(x/2\beta)\cdot2N$. The coefficients are $1/2$ and $-1/4$, so for small fixed $d$ the two signs are strictly opposite with margins proportional to $f$. Move $b$ linearly from $T_N$ to $T_{2N}$, for every choice of corrections. All windows lie after $T_N$ and have span less than $N$, so by~\eqref{eq:lastcross} their ratios are at most $q^{-1}(1+o(1))<R_*$. The moving window test gives a contradiction.

\emph{Case 2: $\lim B_n>0$.} We adapt the two comparisons in the proof of Theorem~\ref{thm:mono}, with buffers that absorb the corrections. Write $d(s,t)=f(s)-f(t)$ for $s\le t$. Choose $0<\delta<\lim B_n$ with $(1-\delta)^{-3}<R_*$; a fixed $K_0>20M$ with $K_0/(K_0+10M)>1-\delta$; and a fixed integer $m$ with $m'=\lfloor(m-1)K_0/(K_0+10M)\rfloor>(1-\delta)m$. For each large $n$ choose $K\ge K_0$ such that, with $L=mK$, losses of a fraction greater than $\delta$ over intervals of length $L$ occur arbitrarily late; this is possible because $B_n>\delta$ and $f$ is monotone. Put $E=MK/K_0$, so that $M\le E<K$ and $\lfloor(L-K)/(K+10E)\rfloor=m'$, and put $\ell_1=K+4E$ and $\ell_2=K+6E$. The ratios $\ell_1/(\ell_2-\ell_1)=(K_0+4M)/(2M)$ and $L/(\ell_2-\ell_1)=mK_0/(2M)$ do not depend on $n$, so we can fix $0<\eta<\delta$ with
\begin{equation}\label{eq:eta2}
\frac{2\ell_1}{\ell_2-\ell_1}\,\eta<\tfrac12\delta(1-\eta).
\end{equation}

Since $f$ has no exponential upper bound, intervals of length $10L$ losing a fraction less than $\eta$ occur arbitrarily late. Take one, $[b_0,b_0+10L]$, starting after an interval of length $L$ that loses more than $\delta$. Let $u$ be the last start at or before $b_0$ of an interval of length $L$ losing exactly the fraction $\delta$, and $v$ the first end at or after $b_0+10L$ of such an interval; both exist by continuity, and $v$ because losses above $\delta$ recur. Every interval of length $L$ inside $[u,v]$ then loses at most the fraction $\delta$, so times in $[u,v]$ within $3L$ of each other have $f$-ratio at most $(1-\delta)^{-3}<R_*$.

\emph{First comparison.} One of the $m$ blocks of length $K$ that tile $[u,u+L]$, say $[\sigma,\sigma+K]$, has $d(\sigma,\sigma+K)\ge\delta f(u)/m$. The $m'$ consecutive blocks of length $K+10E$ starting at $u+L+K$ fit inside $[u+L+K,u+2L]$, which loses at most $\delta f(u+L)=\delta(1-\delta)f(u)$, so one of them loses at most $\delta(1-\delta)f(u)/m'$. Write it as $[\sigma+G-E,\sigma+P+E]$, so that $P=G+K+8E$, $G\ge2K$ and $P+E\le2L$. Use the offsets $(0,K+E,P,G)$. At $b=\sigma$, for all corrections, $[t_1,t_2]\supseteq[\sigma,\sigma+K]$ and $[t_4,t_3]\subseteq[\sigma+G-E,\sigma+P+E]$, so
\[
\Delta=d(t_1,t_2)-d(t_4,t_3)\ge\delta\Big(\frac1m-\frac{1-\delta}{m'}\Big)f(u)>0 .
\]

\emph{Opposite comparison.} We show that some $q_*\in[x,v]$, where $x$ is defined below, satisfies
\begin{equation}\label{eq:second2}
d(q_*-\ell_2,q_*)-d(q_*-P-E,\,q_*-P+K+3E)>c\,f(q_*-P-E)
\end{equation}
for a fixed small $c>0$. Let $b_*$ be the last start in $[b_0,v-10L]$ of an interval of length $10L$ losing at most the fraction $\eta$; since the interval of length $L$ ending at $v$ loses $\delta>\eta$, $b_*<v-10L$, and every interval of length $10L$ starting after $b_*$ and ending by $v$ loses more than the fraction $\eta$. Put $x=b_*+4L$ and $y=v-\ell_2$; note $v-x>6L\ge P+E+L$. Partitioning $[x-P-E,v-P-E]$, which starts after $b_*$, into intervals of length $10L$ gives
\begin{equation}\label{eq:geom}
\int_x^vf(q-P-E)\,dq\le\frac{10L}{\eta}\,f(b_*).
\end{equation}
Suppose~\eqref{eq:second2} fails for every $q\in[x,v]$ and integrate the reverse inequality. The first drop integrates to $\int_{x-\ell_2}^xf-\int_{v-\ell_2}^vf\ge\ell_2(f(x)-f(y))$. The second integrates to the difference of the integrals of $f$ over the intervals of length $\ell_1$ starting at $x-P-E$ and at $v-P-E$; the second of these ends at $v-P+K+3E\le y$ because $P\ge2K+9E$, so the difference is at most $\ell_1(f(x-P-E)-f(y))$. As $b_*\le x-P-E<x\le b_*+10L$, we have $f(x-P-E)-f(x)\le\eta f(b_*)$. With $T=f(x)-f(y)$ and~\eqref{eq:geom},
\[
(\ell_2-\ell_1)T\le\Big(\ell_1\eta+\frac{10cL}{\eta}\Big)f(b_*).
\]
At $q=v$ the interval $[v-P-E,v-P+K+3E]$ lies in $[x,y]$, so the reverse inequality gives $f(y)-f(v)\le T+cf(b_*)$. Since $v-L\ge x$ and the interval of length $L$ ending at $v$ loses exactly $\delta$,
\[
\delta(1-\eta)f(b_*)\le\delta f(x)\le f(x)-f(v)\le2T+cf(b_*)\le\Big(\frac{2\ell_1\eta}{\ell_2-\ell_1}+\frac{20cL}{\eta(\ell_2-\ell_1)}+c\Big)f(b_*),
\]
which contradicts~\eqref{eq:eta2} once $c$ is small, because $L/(\ell_2-\ell_1)$ is fixed. This proves~\eqref{eq:second2}.

\emph{The interpolation.} On the second face put $b=q_*-P-e_3$. Then $t_3=q_*$, $t_4=t_1+G+e_4\le q_*-\ell_2$ and $[t_1,t_2]\subseteq[q_*-P-E,q_*-P+K+3E]$, so~\eqref{eq:second2} gives $\Delta<-c\,f(q_*-P-E)\le-c\max_jf(t_j)$. Interpolate $b$ linearly between $\sigma$ and $q_*-P-e_3$. All times lie in $[u,v]$, each window has span at most $2L$, and the moving window test gives the final contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ratio}]
Translate so that $\Phi(0)=0$ and reflect so that $\Phi$ preserves orientation; reflection preserves rectangle types. Put $f(t)=\area\Phi(B(0,r(t)))/\pi$. It is continuous and nonincreasing, and $\Lambda^{-2}r^2\le f\le\Lambda^2r^2$, so it has no exponential upper bound. Let $W=Z$ and let $a(t)$ be a continuous argument of $W$ in turns. If $f(u)\le2f(v)$ for $u\le v$ then $r(u)\le\sqrt2\Lambda^2r(v)$. For $u\le v$, join $r(u)e(u)$ to $r(v)e(v)$ by a radial segment and an arc of a circle of at most one turn beyond $v-u$; their images have length at most $\Lambda(1+2\pi)r(u)$ and stay at distance at least $r(v)/\Lambda$ from $0$, and a lift of $\arg\Phi(se(t))/2\pi-t$ is periodic in $t$. This bounds $|a(v)-a(u)-(v-u)|$ by a constant $C=C(\Lambda)$, up to an error tending to $0$ along late tails that comes from the perturbation $o(r)$; so~\eqref{eq:argbound} holds on late tails.

\emph{Condition (ii).} The number $\sqrt{f(t)}$ lies between the smallest and largest distances from $0$ of the image of the circle of radius $r(t)$, and so does $|\Phi(r(t)e(t))|$; with the perturbation, $\big||Z(t)|^2/f(t)-1\big|\le D(r(t))^2-1+o(1)$. Choose $\eps_{ii}>0$ with $(1+\eps_{ii})^2-1<\gamma(C(\Lambda),\theta)$; under (ii) with $\eps=\eps_{ii}$, Lemma~\ref{lem:polar} gives the rectangle.

\emph{Condition (i).} Suppose no $\eps_i>0$ works. Then there are $\Phi_n$ with constant $\Lambda$, radii $r_n$ and paths $Z_n$ as in the theorem, with $1-r_n(t+1)/r_n(t)<1/n$ on a tail that misses a $\theta$-rectangle, and with relative perturbation below $1/n$ there. By the case (ii), $\limsup_{s\to0}D_n(s)\ge1+\eps_{ii}$, so each has arbitrarily small $s$ with $D_n(s)>1+\eps_{ii}/2$. Choose such $s_n\to0$ with $ns_n$ below the radius $r_n$ at a time $n$ turns after the start of that tail, and pass to a subsequence along which $\Phi_n(s_n\,\cdot)/s_n$ converges locally uniformly, with the inverses, to a bi-Lipschitz $F$ fixing $0$. For every $\rho>0$ and large $n$ choose a time $t$ with $r_n(t)=\rho s_n$; since the loss per turn is below $1/n$, $r_n(t+h)/s_n\to\rho$ uniformly for $h$ in bounded sets, so the paths $h\mapsto Z_n(t+h)/s_n$, after a shift of at most one turn to match a phase, converge uniformly to $F(\rho e(h))$ on bounded intervals. This is the approximation used in the proof of Lemma~\ref{lem:singular} (compare Step~1 of Section~\ref{sec:A2}), so Lemma~\ref{lem:singular} and Section~\ref{sec:rigid} apply to $F$, and $F$ maps the unit circle to a circle about $0$. But $D_n(s_n)>1+\eps_{ii}/2$ passes to the limit as a non-strict inequality and says that the image of the unit circle under $F$ is not such a circle. Taking $\eps=\min(\eps_i,\eps_{ii})$ proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ratio}]
If $r(t+1)/r(t)\to1$ then condition (i) holds for every $\eps>0$, and $r$ has no exponential upper bound, since $r(t+1)\ge e^{-c}r(t)$ eventually for every $c>0$. For $r(t)=e^{-\sqrt t}$ the ratio tends to $1$, while $r(2T)/r(T)\to0$, so no scaling limit~\eqref{eq:scaling} with a homeomorphism $g$ exists, and $\sum_jr(j)^p<\infty$ for every $p>0$, so Theorem~\ref{thm:A2} gives no conclusion.
\end{proof}

\section{Abrupt drops at a differentiability point}\label{sec:abrupt}

Two revolutions at nearly the same radius are enough
when the rescaled path approaches a noncircular ellipse. The two turns
leave room to vary the four parameters even when the initial phase is
unknown. We first give a quantitative estimate in radians. The square on a noncircular ellipse is a
classical example of transversality~\cite[Proposition~33]{CDM};
see also~\cite[Section~4.1]{MatRect} for the rectangle count.
We need an estimate for continuous paths whose endpoints need not agree.

\begin{lemma}\label{lem:ellipse}
Fix $0<\theta<\pi$. Let $a>b>0$, $k=\tan(\theta/2)$, and choose $\phi\in(0,\pi/2)$
by $b\sin\phi=ka\cos\phi$. Set
\[
 u=a\sin\phi,\quad v=b\cos\phi,\quad m=\min\{u,v,u-kv,v+ku\},\qquad
 h=\frac{m}{8a(1+k)},\quad \eta=\frac{mh}{16(1+k)}.
\]
If a continuous path $Y$ on a closed interval of length $4\pi$ satisfies
$|Y(t)-(a\cos t,b\sin t)|\le\eta$ there, its image contains a
$\theta$-rectangle. For $a=2$, $b=k=1$ one may take $\eta=1/5120$.
\end{lemma}

\begin{proof}
Write $c=\cos\phi$, $s=\sin\phi$. We have $u-kv=k c(a^2-b^2)/b>0$,
so $0<m\le v=bc<ac$ and $h\le c/8$. Let $J$ be positive quarter rotation. For
$\mu,\nu\in\{-1,1\}$ choose parameters $t_{\mu\nu}$ in the middle
$2\pi$ of the interval with cosine $\mu c$ and sine $\nu s$.
Each chosen parameter is at least $\pi$ from either endpoint.
Vary each parameter independently by $d_{\mu\nu}\in[-h,h]$.
Write $P_{\mu\nu}=Y(t_{\mu\nu}+d_{\mu\nu})$, and denote the average
over the four pairs of signs by brackets. Put
\[
 U=\langle\mu P\rangle,\quad V=\langle\nu P\rangle,\quad
 W=\langle\mu\nu P\rangle,\qquad G=(W,V-kJU).
\]
Indeed $P_{\mu\nu}=\langle P\rangle+\mu U+\nu V+\mu\nu W$, so
$G=0$ and $U\ne0$ give the required rectangle. Its two diagonals
can be directed along $U+kJU$ and $U-kJU$, which make angle
$2\arctan k=\theta$. Both half-sides are nonzero and orthogonal, so the
four vertices are distinct.

For the exact ellipse $G(0)=0$. The tangent at parameter $t_{\mu\nu}$
is $(-\nu u,\mu v)$, so the linear part is
\[
 Md=\big(-u\langle\mu d\rangle,\ v\langle\nu d\rangle,\
 (-u+kv)\langle d\rangle,\ (v+ku)\langle\mu\nu d\rangle\big).
\]
The four functions $1,\mu,\nu,\mu\nu$ are an orthonormal basis for the
averaging inner product on the signs. Each entry of $d$ is therefore
a signed sum of its four averages. In fact, for $z=Md$,
\[
 d_{\mu\nu}=-\frac{\mu z_1}{u}+\frac{\nu z_2}{v}
             -\frac{z_3}{u-kv}+\frac{\mu\nu z_4}{v+ku}.
\]
This gives
$\|M^{-1}\|_{\infty\to\infty}\le4/m$. The ellipse has acceleration
bounded by $a$. Taylor's formula and the uniform tube assumption give
a Euclidean error at most $ah^2/2+\eta$ at each vertex after linearisation.
Each signed average has at most that error, so for the actual path, on the whole box,
\[
 \|M^{-1}G(d)-d\|_\infty
 \le \frac4m(1+k)(ah^2/2+\eta)=h/2.
\]
The map $M^{-1}G$ is continuous, even though $Y$ need not be
differentiable. Each coordinate is at most $-h/2$ on its lower face and
at least $h/2$ on its upper face. Theorem~\ref{thm:PM} applied to $M^{-1}G$ gives a zero. Throughout
the box $|U-(ac,0)|\le ah+\eta\le 2ah\le ac/4$ by the speed bound
$a$ and $m\le a$. In particular $U\ne0$.
\end{proof}

\subsection*{Two turns of the spiral}
We return to turns, so $e(t)=(\cos 2\pi t,\sin 2\pi t)$.

\begin{theorem}\label{thm:derivative}
Let $r:[t_*,\infty)\to(0,\infty)$ be continuous and nonincreasing with
$r(t)\to0$. Suppose $Z:[t_*,\infty)\to\R^2$ is continuous and
\[
 Z(t)=p+r(t)L e(t)+o(r(t)),
\]
where $p\in\R^2$ and $L$ is an invertible real linear map.
Every tail of $Z$ contains every rectangle type in either of the following cases.
\begin{enumerate}
\item The singular values of $L$ are unequal and
$\displaystyle\limsup_{t\to\infty}r(t+2)/r(t)=1$.
\item There are no constants $C,d>0$ with $r(t)\le Ce^{-dt}$ eventually.
\end{enumerate}
In particular, let $\Phi$ be a bi-Lipschitz homeomorphism differentiable
at the origin and let $Z(t)=\Phi(r(t)e(t))+o(r(t))$ be continuous.
Then the conclusion holds under condition~(2), or under condition~(1)
with $L=D\Phi(0)$.
\end{theorem}

\begin{proof}
In the first case fix a tail and $0<\theta<\pi$. Take $t_n\to\infty$ with
$r(t_n+2)/r(t_n)\to1$. For $0\le w\le2$,
\[
 \frac{r(t_n+2)}{r(t_n)}
 \le \frac{r(t_n+w)}{r(t_n)}\le 1.
\]
Writing $E(t)=Z(t)-p-r(t)L e(t)$, we thus have
\[
 \sup_{0\le w\le2}
 \left|\frac{Z(t_n+w)-p}{r(t_n)}-L e(t_n+w)\right|
 \le \|L\|\left(1-\frac{r(t_n+2)}{r(t_n)}\right)
     +\sup_{t\ge t_n}\frac{|E(t)|}{r(t)}
 \longrightarrow0.
\]
Write $L=Q\operatorname{diag}(a,b)P$ with $Q,P$ orthogonal and $a>b>0$.
After applying $Q^{-1}$ to the rescaled path, the comparison curve is
$(a\cos x,b\sin x)$ with $x=\beta_n\pm2\pi w$ for some phase $\beta_n$.
This parametrises an interval of length $4\pi$ in one direction or the other.
Choose $n$ so large that $t_n$ is in the given tail and the error is
below $\eta(a,b,\theta)$ from Lemma~\ref{lem:ellipse}. Undoing the
translation, uniform scaling and orthogonal change preserves the rectangle
type. The choice of $n$ may depend on $\theta$.

For the second case, if the limsup were less than one, some $q\in(0,1)$
and $T$ would give $r(t+2)\le q r(t)$ for all $t\ge T$. Iterating and
using monotonicity gives $r(t)\le r(T)q^{\lfloor(t-T)/2\rfloor}$,
an exponential upper bound. Thus the first case applies whenever the
singular values differ. When they agree, $x\mapsto p+Lx$ is a similarity
and $D(s)=1$ for every $s$. Apply Theorem~\ref{thm:ratio}(ii) to this
affine map, with the given $o(r(t))$ error.

Finally take $p=\Phi(0)$ and $L=D\Phi(0)$. Differentiability gives the
required expansion. The lower Lipschitz bound passes to the derivative,
so $|Lx|\ge |x|/\Lambda$ for all $x$ and $L$ is invertible.
\end{proof}

\smallskip\noindent\textbf{Example.} For integers $n\ge2$, interpolate linearly between the
values $4^{-n}$ at $3n$, $(1-1/n)4^{-n}$ at $3n+2$ and $4^{-n-1}$
at $3n+3$. The radius on $[6,\infty)$ decreases strictly and is bounded above by
$4\exp(-t\log(4)/3)$. Yet $r(3n+2)/r(3n)=1-1/n$.
In particular, the two-turn ratio test holds while the exponential upper bound
rules out case~(2) of Theorem~\ref{thm:derivative}. Taking $L=\operatorname{diag}(2,1)$ gives every type on every tail,
even with a continuous $o(r)$ perturbation. This is an assertion about
the open path itself, without a closing arc.

\section{What is left}\label{sec:open}

The unrestricted problem is open, and so is the case of finite $p$-variation for any fixed $p>2$. That case cannot be reached through Liouville regularity alone: Theorem~\ref{thm:sharp} gives curves of finite $p$-variation for every $p>2$ that are not Liouville regular. For spirals with no exponential upper bound,
Theorem~\ref{thm:derivative} handles arbitrary drops when the distortion
is differentiable at the centre. Our arguments still leave the general
case of a bi-Lipschitz distortion with no derivative there, where neither
the loss per turn nor the eccentricity satisfies Theorem~\ref{thm:ratio}.
A typical difficulty is a sequence of long nearly flat stretches separated
by sudden drops. When there is no distortion, Theorem~\ref{thm:mono} covers every nonincreasing radius that tends to $0$ without an exponential upper bound. Theorem~\ref{thm:radial} needs the arc to cross each small circle once; an arc that returns to the same radius many times does not give a continuous angle profile, and we do not know what should replace it.

The proofs of Theorems~\ref{thm:A} and~\ref{thm:A2} use that the curve contains whole families of nearly circular loops at every scale near one point. Finitely many turns at each scale can be enough. The inward branch of the coil of Asano and Ike~\cite[Lemma~6.5]{AI2} with $N$ turns, scaled to unit size, has squared radius $(1/2-s/4)^2$ and angle $Ns+1/2$ turns at time $Ns$, $0\le s\le1$, so it satisfies~\eqref{eq:polar} exactly with $T_n=N$. Lemmas~\ref{lem:nosign} and~\ref{lem:affexp} use nothing else, and this profile is neither affine nor of the form $Ce^{cs}+\alpha$; so for each $\theta$ the coil contains a $\theta$-rectangle once $N$ is large. It would be interesting to know whether a curve that fails Liouville regularity must always contain nearly circular loops whose squared radii follow a profile that is neither affine nor exponential, either in whole families at every scale or in single coils with many turns.

\section*{Formal verification}
The \href{https://doi.org/10.5281/zenodo.25166552}{version~2 archive} includes a Lean~4 formalisation (Mathlib, standard axioms only) of the algebraic and elementary steps: the two identities $z+w=x+y$ and $z-w=e^{-i\theta}(y-x)$ behind Lemma~\ref{lem:vertices} (the geometric conclusion for $x\ne y$ is not formalised), Lemma~\ref{lem:alt}, the Jacobian determinant in the proof of Lemma~\ref{lem:local}, the two linear equations behind~\eqref{eq:det} and the vanishing of their determinant, the trace and commutation facts about $2\times2$ matrices used in Proposition~\ref{prop:circles}, the midpoint step of Lemma~\ref{lem:affexp}, the inequalities between the times in the proof of Theorem~\ref{thm:mono} (as real inequalities under stated hypotheses; the choice of integers and the floor are not formalised), the summation at the end of Section~\ref{sec:A2}, and the scale arithmetic of Section~\ref{sec:twisted}. The topological and analytic steps (Theorems~\ref{thm:AI} to~\ref{thm:PM}, Rademacher's theorem, the Taylor expansions, and Sections~\ref{sec:area} to~\ref{sec:rigid} beyond the identities named) are not formalised, and neither are Sections~\ref{sec:signed} to~\ref{sec:ratio}, added in the second version.

For Section~\ref{sec:abrupt}, the additional Lean file \texttt{Ellipse.lean}
checks four algebraic statements. These are the strict sign of $-u+kv$,
triviality of the kernel of the displayed linear map, the scalar identity
giving the face margin and the half-side bound. A separate symbolic
calculation using diagonal midpoints and a rotation through $-\theta$
checks the inverse formula. The perturbation argument, the use of
Poincar\'e--Miranda and the passage to the spiral are proved on paper.

\section*{Acknowledgement and use of AI}
The proofs in the first two versions were found by Codex (OpenAI) in three rounds of attempts on the problem directed by the author; Theorems~\ref{thm:sharp}, \ref{thm:ratio}, \ref{thm:radial} and Proposition~\ref{prop:signed}, new in the second version, come from the third round. Those proofs were then checked independently: by Claude Opus 5.5 (Anthropic), which re-derived each step, and, for Theorems~\ref{thm:A}, \ref{thm:A2}, \ref{thm:sharp}, \ref{thm:ratio}, \ref{thm:radial} and Proposition~\ref{prop:signed}, also by a separate Codex check. Claude also searched the literature; the earlier notes of Section~\ref{sec:earlier} and the precedents of Fabian and Nagumo were found later, by a Codex referee review of the release, and the precedents for the second version's results (the notes' Lemma~6, Theorem~10 and Corollaries~11 and~12, Li and Pan's Example~5.1, Guo's three point property and Asano and Ike's Remark~3.6) by a Codex referee review of the second version. Claude wrote the exposition, figures, verification code and Lean formalisation
for those versions. For version~3, OpenAI's Codex developed the quantitative
ellipse argument from an earlier observation in the third round, rechecked
it using the diagonal equations, and prepared the new text and checks.
The earlier Claude review did not cover Section~\ref{sec:abrupt}. The author takes responsibility for the content.

\end{document}